\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=455pt,textheight=643pt,top=70pt,
            headheight=14pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,55,100}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,
 linktoc=all,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={The Haagerup Property for One-Relator Groups},
 pdfauthor={George Huo and Yusuf Sheikh},
 pdfsubject={Proper affine isometric actions and the structure of countable one-relator groups},
 pdfkeywords={Haagerup property, one-relator groups, abelian covers, group presentations, Lean 4}}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\makeatletter
\def\ps@paper{\let\@mkboth\markboth
  \def\@oddhead{\small\textit{George Huo and Yusuf Sheikh}\hfil\textit{\rightmark}}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot
  \def\sectionmark##1{\markright{\thesection\enspace ##1}}
  \def\subsectionmark##1{}}
\makeatother
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\DeclareRobustCommand{\code}[1]{{\small\texttt{\detokenize{#1}}}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\thinspace #1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{0.4em}
{\LARGE\bfseries The Haagerup Property for\\[4pt] One-Relator Groups\par}
\vspace{13pt}
{\large George Huo and Yusuf Sheikh\par}
\vspace{5pt}
30 December 2026
\end{center}
\vspace{3pt}
\begin{abstract}
\noindent
We prove that every countable one-relator group admits a metrically proper
affine isometric action on a real Hilbert space. In particular this answers
Question 21.30 of the \emph{Kourovka Notebook} for every finite set of
generators.

Let $\mathcal C$ be the least class containing free groups, closed under
extensions with infinite cyclic quotient, and containing a group whenever
it contains all its finitely generated subgroups. We prove that every
countable torsion-free one-relator group belongs to $\mathcal C$. For
a proper power we enlarge the initial class to allow finite factors.

The main step concerns a single equation over a group in the class.
We mark the occurrences of a variable at the initial points of the
positively oriented edges. A homomorphism to a torsion-free group
separating these marks suffices to preserve both the class and the
embedding of the coefficient group. The proof treats a family of
alternating equations simultaneously. When a lift to an abelian cover
keeps all the occurrences on one sheet, we descend on the coefficients
while preserving the common tuples along rows and columns.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{A Lean~4 formalization accompanies the paper. See Section~\ref{sec:lean} for the statements checked and page~\pageref{sec:disclosure} for author contributions and use of AI.}
\endgroup
\section{Introduction}\label{sec:intro}
Consider the Baumslag--Solitar group $\langle a,t\mid t a^2 t^{-1}=a^3\rangle$.
Gal and Januszkiewicz proved the Haagerup property for all
Baumslag--Solitar groups \cite[Corollary~1 and Example~1]{GJ}. We use this example
to illustrate the first step of the proof.
Send $t$ to $1\in\ZZ$ and $a$ to zero. Writing $a_j=t^jat^{-j}$, we obtain for the kernel the
presentation
\[
       \bigl\langle a_j\ (j\in\ZZ)\ \bigm|\ a_{j+1}^2=a_j^3
                       \ (j\in\ZZ)\bigr\rangle .
\]
On a finite interval each new relation joins a fresh cyclic group to
the groups already present. The normal form for an amalgamated product
keeps the old group embedded when the interval is enlarged.

For a general word of exponent sum zero in $t$, the new generator at
the highest level can occur several times in one relation. We then have
an alternating word in two groups. Even if we know how to handle shorter
words, passing to a cover can produce infinitely many words of the
original length. Which of these words can we shorten simultaneously,
and why do the groups already constructed survive the new relations?

\subsection{The results}

Write $F(X)$ for the free group on $X$. For $r\in F(X)$ denote its
normal closure by $\ncl{r}$ and put
\[
                         G(X,r)=F(X)/\ncl{r}.
\]

A discrete group
$G$ has the \emph{Haagerup property} in the action formulation if it
acts by isometries on a real Hilbert space $H$ and, for every $R\geq0$,
\begin{equation}\label{eq:proper}
                \{g\in G:\|g\cdot 0\|\leq R\}\quad\text{is finite}.
\end{equation}
The point $0$ can be replaced by any point of $H$. Indeed, the
displacements at two points differ by at most twice their distance.
The action laws give bijective isometries, which are affine by the
Mazur--Ulam theorem~\cite{MU}.

\begin{theorem}\label{thm:main}
Every countable group admitting a one-relator presentation has the
Haagerup property. More precisely, for every countable set $X$ and
every $r\in F(X)$ there are a real Hilbert space $H$ and a homomorphism
$\rho\colon G(X,r)\to\operatorname{Isom}_{\mathrm{aff}}(H)$ such that
\[
       \{g\in G(X,r):\|\rho(g)v-w\|\leq R\}
       \quad\text{is finite for all }v,w\in H,\ R\geq 0 .
\]
\end{theorem}

This includes the identity relator, unused generators and all proper
powers. Countability is forced by \eqref{eq:proper}, since the balls
of positive integral radii cover $G$. We return to arbitrary generating
sets in Section~\ref{sec:conclusion}.

There is a group-theoretic assertion behind Theorem~\ref{thm:main}.
Let $\mathcal C$ be generated from free groups by extensions with
infinite cyclic quotient and by passage from all finitely generated
subgroups to their ambient group. For $\mathcal W$ we also allow,
at the initial step, subgroups of the free product of a free group
with copies of a fixed finite group. The finite group can vary from
one initial step to another. See Definition~\ref{def:group-classes}.

\begin{theorem}\label{thm:structure}
Let $X$ be countable. Then $G(X,r)$ belongs to $\mathcal W$, and
$G(X,r)$ belongs to $\mathcal C$ if and only if it is torsion-free.
More precisely, suppose $R$ is a nonempty cyclically reduced word
which is not a proper power and $m\geq 1$. Then
\[
 G(X,R)\in\mathcal C,\qquad G(X,R^m)\in\mathcal W,
 \qquad \operatorname{ord}_{G(X,R^m)}(R)=m.
\]
\end{theorem}

The order formula and the torsion-freeness of the group with
nonpower relator are classical results of Karrass, Magnus and Solitar
\cite[Theorems~1 and~3]{KMS}. The structural assertions here concern
membership in $\mathcal C$ and $\mathcal W$.

\subsection{Previous work}

Seirios asked the question on MathOverflow in 2015 \cite{MO}.
J.~O.~Button later recorded it as a well-known question in the
\emph{Kourovka Notebook} \cite[Problem~21.30, p.~183]{Kourovka}.
For the action formulation and the permanence properties of the
Haagerup property see \cite{CCJJV}.

Several cases follow from earlier structure theorems. Wise
\cite[Corollary~19.2]{Wise} proved virtual compact specialness for
finitely generated one-relator groups with torsion. Linton
\cite[Theorem~7.2]{LH} established hyperbolicity and virtual
specialness under the negative immersions hypothesis. Kielak and Linton
\cite[Corollaries~1.2, 1.4 and~1.5]{KL} proved virtual free-by-cyclicity
in the torsion, negative immersions and small cancellation cases.
A countable virtually free-by-cyclic group has the Haagerup property
by the free group, cyclic extension and finite-index arguments of
Section~\ref{sec:action}.

Two preprints of OpenAI claim that finitely generated one-relator
groups containing no Baumslag--Solitar subgroup are hyperbolic
\cite[Theorem~1.1]{OAH} and that hyperbolic one-relator groups are
virtually compact special \cite[Theorem~1.1]{OAV}. Taken together
with \cite[Corollary~1.3]{KL}, these statements would also give
virtual free-by-cyclicity for finitely generated one-relator groups without Baumslag--Solitar
subgroups. We use neither preprint in the proof.

Linton \cite[Corollary~1.2]{Linton} proved that a one-relator group
is residually rationally solvable if and only if some finite term
of its rational derived series is free. For countable groups this already implies membership in
$\mathcal C$. Indeed, each successive quotient is torsion-free
abelian. Each such quotient is the directed union of its finitely
generated free abelian subgroups. Take their preimages in the
preceding term of the series. Apply Lemma~\ref{lem:class-closure} at each step. This covers,
for instance, the nonpower case of partially positive relators
\cite[Theorem~2.1]{KHO}. The Baumslag--Gersten examples discussed in
\cite[Section~1]{Linton} show why residual solvability of the
presented group cannot be assumed.

Related work uses the edges traversed by a relator for other
purposes. Poulin and Wr\'obel \cite{PW} study the cost of one-relator
groups, and Son \cite{Son} uses their edge replacements in a proof
of soficity. Here we need actual embeddings at the finite stages. A word that survives one stage must survive every enlargement.

\subsection{The argument}

Our starting point is the method of recording heights in Magnus'
proof of the Freiheitssatz \cite{Magnus}. For background see
\cite{MKS,LNB}. In the base case we track a finite list of coefficients in a free
\emph{image}. Their depths in its derived series give a decreasing
bound for the descent. For a proper power $R^m$
we adjoin an element of order $m$ and identify it with $R$.
This lets us count occurrences in $R$ independently of $m$.

Here is the additional issue when two groups $A,B$ occur in an
alternating relation. Conjugate $B$ by a new letter $x$ and consider
\[
                      \prod_{\nu=1}^{m} a_\nu x b_\nu x^{-1}=1.
\]
The letter $x$ now occurs $2m$ times. If the relation came from
$m$ visits to the highest level of a walk of length $2m$, we have
gained nothing in length. In a cover the lifts of this equation
share vertex groups. We organize them by putting one group at each
row, another at each column, and one letter at each occupied cell.
The left coefficients repeat down a column and the right coefficients
repeat along a row. This pattern persists when a whole equation
survives on one sheet. It also gives independent characters after
one part of the diagram has been solved. The characters separate
occurrences in the remaining equations.

The proof of Theorem~\ref{thm:sim} in Sections~\ref{sec:statements}--\ref{sec:variable}
gives the two assertions needed for this argument. Section~\ref{sec:roots}
constructs the separating homomorphisms for ordinary relators and proves
Theorem~\ref{thm:structure}. Sections~\ref{sec:action} and
\ref{sec:conclusion} pass to proper actions. The last section describes
the Lean~4 formalization, including a separate statement of the
conclusion using the affine isometry group.

\clearpage
\begingroup
\renewcommand{\contentsname}{Contents}
\renewcommand{\markboth}[2]{}
\tableofcontents
\endgroup
\markright{1\enspace Introduction}
\section{Two classes of groups}\label{sec:hierarchy}

In a cover of a presentation, several conjugates of one coefficient may
appear in place of the original coefficient.  We shall need an induction
that allows this increase in the number of coefficients.  The two classes
below admit the same induction, provided we specify which elements may
be followed into a cover.

\subsection{The classes and their closure properties}

All groups in this section are countable.  We work up to isomorphism.
For a group \(D\) and a countable set \(I\), write \(D^{*I}\) for the
free product of copies of \(D\) indexed by \(I\).  The empty free product
is trivial.

\begin{definition}\label{def:group-classes}
For a class \(\mathcal B\), let \(\mathcal H(\mathcal B)\) be the least
class containing \(\mathcal B\) and closed under the following two rules.
\begin{enumerate}
\item If \(p\colon G\twoheadrightarrow\mathbb Z\) and
      \(\ker p\in\mathcal H(\mathcal B)\), then \(G\in\mathcal H(\mathcal B)\).
\item If every finitely generated subgroup of \(G\) belongs to
      \(\mathcal H(\mathcal B)\), then \(G\in\mathcal H(\mathcal B)\).
\end{enumerate}
For \(\mathcal C\) take as \(\mathcal B\) the free groups.  For
\(\mathcal W\) take as \(\mathcal B\) the groups that embed in
\[
                    P^{*I}*F,
\]
where \(F\) is free and \(P\) is a single finite group, the same for
every factor indexed by \(I\).  The choices of \(P,I,F\) may depend on the
group being embedded.  We write \(\mathcal H\) for either class and call
the corresponding \(\mathcal B\) its base class.
\end{definition}

Thus \(\mathcal C\subseteq\mathcal W\).  We use induction on the
construction of a group in \(\mathcal H\).  Indeed, to prove an assertion
for this least class, it suffices to prove it on the base class and to
prove that the groups in \(\mathcal H\) satisfying it are closed under
both rules.

\begin{lemma}\label{lem:class-closure}
Each \(\mathcal H\) is closed under subgroups and directed unions.
More generally, \(G\in\mathcal H\) if each finite subset of \(G\)
lies in a subgroup belonging to \(\mathcal H\).
If \(p\colon G\to\mathbb Z^r\) has \(\ker p\in\mathcal H\), where
\(r<\infty\), then \(G\in\mathcal H\).  Every group in \(\mathcal C\)
is torsion-free.
\end{lemma}

\begin{proof}
We first prove that every subgroup of \(G\in\mathcal H\) belongs to
\(\mathcal H\).  For the base classes this follows from the
Nielsen--Schreier theorem \cite[I, \S3.3]{Serre} and the definition of the enlarged
base class.  Suppose \(p\colon G\twoheadrightarrow\mathbb Z\) is the
map in the first rule.  For \(D\le G\), the induction hypothesis gives
\(D\cap\ker p\in\mathcal H\).  The quotient \(p(D)\) is either trivial
or infinite cyclic, so \(D\in\mathcal H\).  In the second rule every
finitely generated subgroup of \(D\) is already a finitely generated
subgroup of \(G\), and the rule applies to \(D\).

If each finite set lies in a subgroup in \(\mathcal H\), the subgroup
generated by that set belongs to \(\mathcal H\) by what we have just
proved.  The second rule now applies.  This includes directed unions.
For \(p\colon G\to\mathbb Z^r\), let \(G_j\) be the subgroup on which
the first \(j\) coordinates of \(p\) vanish.  Starting with
\(G_r=\ker p\), pass successively to \(G_{j-1}\), using that
\(G_{j-1}/G_j\) is a subgroup of \(\mathbb Z\).
Finally, free groups are torsion-free.  A torsion element maps to zero
in \(\mathbb Z\) and generates a finitely generated subgroup, so both
rules preserve torsion-freeness.
\end{proof}

For comparison, Linnell's class \cite{Linnell} starts with free groups
and allows directed unions and extensions with elementary amenable
quotient. Both classes here lie in it. Indeed, the base groups for
$\mathcal W$ have a free normal subgroup of finite index by
Lemma~\ref{lem:base-projection}. Kielak and Linton proved free-product
closure for Linnell's class \cite[Proposition~1.3]{KLR}. We need this
closure with the more restrictive rules of Definition~\ref{def:group-classes}.

\begin{lemma}\label{lem:class-products}
The classes \(\mathcal C\) and \(\mathcal W\) are closed under countable
free products.
\end{lemma}

\begin{proof}
We prove the assertion for both classes at once.  First, if \(D,E\)
belong to the base class, so does \(D^{*I}*E\).  This is immediate for
free groups.  In the other case let \(P\) and \(R\) be the finite groups
used for \(D\) and \(E\), respectively.  In the free product of their
ambient groups, embed each finite factor in a separate copy of
\(P\times R\) by the appropriate coordinate map.  The free factors
coming from free groups combine to a free group.  The required maps
are injective by the normal form theorem for free products.

Here is the calculation for the cyclic extension rule.  Suppose
\(p\colon G\twoheadrightarrow\mathbb Z\) has kernel \(N\) and
\(I\ne\varnothing\).  On \(\Gamma=G^{*I}*E\) take the homomorphism
\(h\) equal to \(p\) on each copy of \(G\) and zero on \(E\).
We claim that
\begin{equation}\label{eq:free-product-kernel}
       \ker h\ \lhook\joinrel\longrightarrow\
       N^{*I} * E^{*\mathbb Z} * F(I\times\mathbb Z),
\end{equation}
where \(F(Y)\) denotes the free group on \(Y\).  To see this, choose
\(s\colon\mathbb Z\to G\) with \(p(s(u))=u\).  Write \(z_{i,u}\) for
the free letter indexed by \((i,u)\), and use subscripts for inclusions
of factors.  Starting at height \(u\), read \(g_i\) and \(e\in E\) as
\[
 R_u(g_i)=z_{i,u}
       \bigl(s(u)g s(u+p(g))^{-1}\bigr)_i z_{i,u+p(g)}^{-1},
 \qquad R_u(e)=e_u .
\]
A letter changes the height by its \(h\)-value.  For two successive
letters from \(G_i\), the adjacent \(z\)-letters cancel and so do the
intermediate section values.  Letters from \(E\) multiply in the copy
at the current height.  Thus the reading respects multiplication in
each factor and defines maps on \(\Gamma\) with
\[
                  R_u(ab)=R_u(a)R_{u+h(a)}(b).
\]
In particular \(R_0\) is a homomorphism on \(\ker h\).  Map the group on
the right of \eqref{eq:free-product-kernel} to \(\Gamma\) by the natural
inclusions of \(N_i\), by sending all \(E_u\) identically to \(E\), and by
sending \(z_{i,u}\) to \(s(u)_i^{-1}\).  This map takes \(R_u(a)\) to \(a\)
for every \(u\), first on letters and hence on products.  This proves
the claim.

We now show that
\begin{equation}\label{eq:free-product-aux}
                  G^{*I}*E\in\mathcal H
\end{equation}
for \(G\in\mathcal H\) and \(E\) in the base class, simultaneously for
all \(I,E\).  Induct on \(G\).  The base case was proved above.
In a cyclic extension with \(I\ne\varnothing\), the group
\(E^{*\mathbb Z}*F(I\times\mathbb Z)\) belongs to the base class.
Apply the induction hypothesis to \(N\) with this group in place of
\(E\), then use \eqref{eq:free-product-kernel}, subgroup closure and
the cyclic extension rule.  The empty index set gives \(E\) itself.
In the local rule, each finite set of words uses only finitely many
elements of \(G\) across all copies.  Let \(D\le G\) be the subgroup
generated by these elements.  The words lie in \(D^{*I}*E\), which
embeds by normal form and belongs to \(\mathcal H\) by induction.
Lemma~\ref{lem:class-closure} applies.

Repeat the induction on \(G\) for \eqref{eq:free-product-aux} with
arbitrary \(E\in\mathcal H\).  At the base, \(G^{*I}\) belongs to the
base class, so the first assertion applied to \(E\) with a singleton
index set gives \(E*G^{*I}\in\mathcal H\).  At the extension step the
first assertion gives \(E^{*\mathbb Z}*F(I\times\mathbb Z)\in\mathcal H\),
as needed for the new induction hypothesis.  The local step is unchanged.
Taking \(I\) to be a singleton gives binary free products.  A countable
free product is the directed union of its finite subproducts.
\end{proof}

\subsection{Detection and passage to a free group}

\begin{definition}
An element \(b\in B\) is \emph{detected} if there is a homomorphism
\(f\colon B\to L\) to a torsion-free group with \(f(b)\ne 1\).
\end{definition}

Detection passes to subgroups containing the element, by restriction,
and to conjugates, by the same homomorphism.  In \(\mathcal C\) it is
equivalent to being nontrivial.  In \(\mathcal W\) there is a useful
distinction between a finite-index subgroup and a quotient.

\begin{lemma}\label{lem:base-projection}
Let \(B\) belong to the base class for \(\mathcal W\).
Then \(B\) has a normal free subgroup of finite index.
There is also an epimorphism \(\pi\colon B\twoheadrightarrow F_0\)
onto a free group through which every homomorphism from \(B\) to a
torsion-free group factors.  In particular, \(\pi(b)\ne 1\) for
every detected element \(b\).
\end{lemma}

\begin{proof}
Embed \(B\) in \(P^{*I}*F\).  The homomorphism to \(P\) identifying
each finite factor with \(P\) and killing \(F\) is injective on every
conjugate of each finite factor.  The kernel of its restriction to
\(B\) therefore has trivial intersection with all those conjugates.
By the Kurosh subgroup theorem \cite[I, \S5.5, Theorem~14]{Serre}, this kernel is a
free product of a free group and subgroups of conjugates of \(F\).
It is free by Nielsen--Schreier and has index at most \(|P|\).

Apply the same subgroup theorem to \(B\) itself, collecting the free
factors into \(F_0\).  This gives a decomposition
\[
                     B=F_0 * \mathop{*}_{j\in J} D_j
\]
with each \(D_j\) a subgroup of a conjugate of a copy of \(P\).
The projection killing the \(D_j\) has the stated factorization
property, since every \(D_j\) is finite.
\end{proof}

We use the finite-index subgroup for Hilbert space actions.  For the
induction below we use the projection, which is defined on all of \(B\).
A detected element need not belong to the finite-index subgroup.

\subsection{Descent on a finite list}

Write \(F^{(0)}=F\) and \(F^{(j+1)}=[F^{(j)},F^{(j)}]\).
We recall a length bound that works even when \(F\) has infinite rank.

\begin{lemma}\label{lem:derived-length-bound}
A nonempty reduced word representing an element of \(F^{(j)}\) in a
free group \(F\) has length at least \(2j+1\).
\end{lemma}

\begin{proof}
The case \(j=0\) is immediate.  Put \(N=F^{(j)}\) and consider the
labelled Cayley graph of \(F/N\) for a free basis of \(F\), retaining
loops and parallel edges.  Each oriented basis edge is distinguished
by its initial vertex and label.  For a fixed such edge, the signed
number of traversals by a word in \(N\) starting at \(1\) defines a
homomorphism \(N\to\mathbb Z\).  Free cancellation preserves the count,
and paths for words in \(N\) concatenate at \(1\).
Consequently a word in \([N,N]\) has zero signed count on every edge.
Its first edge must be traversed in reverse later in the word.  Between
these two traversals lies a closed path at the terminal vertex of the
first edge.  The intervening word belongs to \(N\), and it is reduced
and nonempty since the original word is reduced.  Its length is at least
\(2j+1\) by induction.  The two traversals add two more letters.
\end{proof}

For \(x\ne 1\) the derived depth
\(\max\{j\mid x\in F^{(j)}\}\) is therefore finite.  A finite list of
nonidentity elements has a common bound on these depths.  We shall
decrease this bound for a free \emph{image} of the group, which allows
the group itself to contain torsion.

\begin{lemma}[Descent on detected elements]\label{lem:descent}
Let \(\mathcal P(B,\mathbf b)\) be an assertion for \(B\in\mathcal H\)
and a finite list \(\mathbf b\) of detected elements of \(B\).
Assume the following three conditions.
\begin{enumerate}
\item \(\mathcal P(B,\varnothing)\) holds for every \(B\in\mathcal H\).
\item For a group \(B\) and list \(\mathbf b\), it suffices to prove
      \(\mathcal P(D,\mathbf b)\) for every finitely generated subgroup
      \(D\le B\) containing the entries of \(\mathbf b\).
\item Let \(B\) be finitely generated, \(\mathbf b\) nonempty, and
      \(q\colon B\twoheadrightarrow Q\) an epimorphism onto a free abelian
      group of positive finite rank.  Put \(K=\ker q\).  For every such
      \(q\), the following implication holds.  If
      \(\mathcal P(K,\mathbf c)\) holds for every finite list \(\mathbf c\)
      in \(K\) whose entries have the form
      \[
             c=s b s^{-1},\qquad s\in B,\quad b\in\mathbf b,
      \]
      then \(\mathcal P(B,\mathbf b)\) holds.
\end{enumerate}
Then \(\mathcal P(B,\mathbf b)\) holds for every such pair.
\end{lemma}

\begin{proof}
First suppose there is a homomorphism \(\pi\colon B\to F\) to a free
group and an integer \(d\ge 0\) such that
\begin{equation}\label{eq:derived-cutoff}
                 \pi(b)\notin F^{(d)}\qquad(b\in\mathbf b).
\end{equation}
We prove the assertion by induction on \(d\), allowing \(B,F,\pi\)
and the list to vary.  For \(d=0\) the list is empty.  For \(d>0\)
we may assume the list is nonempty.  Use condition~(2) and fix a
finitely generated \(D\le B\) containing its entries.  The image
\(L=\pi(D)\) is a nontrivial finitely generated free group.  Take
\[
       q\colon D\twoheadrightarrow L\twoheadrightarrow L/[L,L],
       \qquad K=\ker q.
\]
The quotient has positive finite rank, and \(\pi(K)\subseteq [L,L]\).
For every \(c=sbs^{-1}\in K\) with \(s\in D\) and \(b\in\mathbf b\),
\[
       \pi(c)\notin [L,L]^{(d-1)}=L^{(d)} .
\]
Indeed \(L^{(d)}\subseteq F^{(d)}\), and \(F^{(d)}\) is normal in \(F\).
Thus \(\pi|_K\), viewed as a map into the free group \([L,L]\), satisfies
\eqref{eq:derived-cutoff} with \(d-1\) for every list allowed in
condition~(3).  Its entries are detected in \(K\) by restriction of the
original detecting maps.  Induction proves the assertions on \(K\).
Condition~(3) now gives \(\mathcal P(D,\mathbf b)\), completing the
induction on \(d\).

For the general case we prove by induction on the construction of
\(G\in\mathcal H\) that the conclusion holds for all \(B\le G\).
In the base case \(B\) is itself in the base class.  Use the identity
map when \(B\) is free and the projection of
Lemma~\ref{lem:base-projection} in the enlarged base class.
Lemma~\ref{lem:derived-length-bound} gives a common \(d\) in
\eqref{eq:derived-cutoff} for the finite list.

Suppose next that \(p\colon G\twoheadrightarrow\mathbb Z\) has kernel
\(N\), with the assertion known for all subgroups of \(N\).  By
condition~(2) take \(D\le B\) finitely generated containing the given
nonempty list.  If \(p(D)=0\), apply the induction hypothesis to \(D\).
Otherwise use \(D\twoheadrightarrow p(D)\) in condition~(3).  Its kernel
is \(D\cap N\), so the induction hypothesis applies to every required
list in the kernel.  Finally, in the local rule for \(G\), each such
\(D\) is a finitely generated subgroup of \(G\) and the induction
hypothesis applies to it directly.  This proves the claim.
\end{proof}

Condition~(2) allows additional prescribed finite data in the subgroup
\(D\), since the hypothesis supplies the assertion for every such
\(D\).  Condition~(3) permits repetitions and arbitrarily many conjugates
of any one entry.  The uniform decrease in \eqref{eq:derived-cutoff}
is what makes this freedom possible.
\section{Marked occurrences and the two assertions}\label{sec:statements}

We work with countable groups until Section~\ref{sec:conclusion}.
Fix $\mathcal H=\mathcal C$ or $\mathcal W$. A presentation over $A$
with letters $x_e$ means the quotient of $A*F(\{x_e\})$ by the
normal closure of the indicated relators. In particular we have a map
from $A$ to the presented group. Injectivity of this map will be a
conclusion.

\subsection{Marking a word}

Let $W$ be a spelling with coefficients in $A$ and a distinguished
letter $x$. The spelling is part of the data. We count occurrences
before any free cancellation. In a group where $W=1$, follow the
successive prefix products around $W$, starting at $1$. With a
traversal of $x$ associate the initial point of the underlying
positively oriented edge. Thus, writing $P$ for the prefix just
before a traversal, its \emph{mark} is
\[
      \begin{cases}
        P &\text{for }x,\\
        Px^{-1} &\text{for }x^{-1}.
      \end{cases}
\]
These are group elements at cuts in the spelling. The cut at the end
agrees with the cut at the beginning.

\begin{definition}\label{def:certificate}
A \emph{certificate} for the marked word is a homomorphism from
the presented group to a torsion-free group $L$ under which its
marks have pairwise distinct images. For a family of words we use a
single homomorphism, testing distinctness separately in each word
for its specified letter.
\end{definition}

We can always replace $L$ by the image of the homomorphism. Moving
the starting cut of the relator translates all prefix products by a
common left factor. Reading the inverse traverses the same edges in
reverse order and leaves their positively oriented initial points
unchanged. These operations preserve the condition.

For example, mark $t$ in $t a^2 t^{-1} a^{-3}$. The marks are $1$
and $t a^2 t^{-1}$. The group of maps $u\mapsto c u+d$ on $\mathbb Q$
with $c\in\mathbb Q_{>0}$ and $d\in\mathbb Q$ is torsion-free, as one
sees by first taking the slope. Sending $a$ to $u\mapsto u+1$ and
$t$ to $u\mapsto 3u/2$ gives a certificate. The second mark acts by
translation through $3$. Only this separation is needed from the
affine representation.

\subsection{The simultaneous induction}

\begin{theorem}\label{thm:sim}
For either choice of $\mathcal H$ the following assertions hold for
all $n,m\geq 1$.
\begin{description}
\item[$T_n$.]
Let $A\in\mathcal H$ and let $W$ have $n$ occurrences of $x^{\pm1}$
over $A$. If $W$ has a certificate, then
\[
             \langle A,x\mid W=1\rangle\in\mathcal H
\]
and the map from $A$ is injective.
\item[$S_m$.]
Let $A,B\in\mathcal H$ and $W=a_1 b_1\cdots a_m b_m$ with
$a_i\in A$, $b_i\in B$. Suppose that under a homomorphism
\[
            (A*B)/\ncl{W}\longrightarrow L
\]
to a torsion-free group, the $2m$ prefixes immediately before the
successive syllables have distinct images. Then the quotient belongs
to $\mathcal H$ and the maps from $A$ and from $B$ are injective.
\end{description}
\end{theorem}

In $S_m$ the final prefix is omitted, so the identity is tested
once. We refer to its hypothesis as the \emph{alternating certificate}.
Each syllable has nontrivial image by comparison of adjacent cuts.

Two earlier results help distinguish the roles of the hypotheses.
Recall that a group is locally indicable if each nontrivial finitely
generated subgroup maps onto $\ZZ$. For locally indicable $A,B$,
the two factor embeddings in $S_m$ already follow from the
Freiheitssatz of Brodski\u{\i}, Howie and Short
\cite{Brodskii,Howie81,Short}, in the form of
\cite[Theorem~2.1]{HS}. Indeed, the nontrivial syllables give a
cyclically reduced word of length at least two. Here $A$ and $B$ can have torsion
when we work in $\mathcal W$, and we also need the conclusion
about the class of the quotient.

A closely related separation condition occurs in Linton's kernel
theorem \cite[Theorem~3.2]{Linton}. For countable $A,B$, take a
cyclically reduced nonpower $w\in A*B$ of syllable length at least two
and $k\geq 1$. If a map from $(A*B)/\ncl{w^k}$ to a locally
indicable group detects every nonempty proper subword of $w$,
Linton decomposes its kernel as a free product of a free group,
subgroups of the two factors and copies of $\ZZ/k\ZZ$.
When two prefixes have equal images, the
intervening subword maps to the identity. Here the target need only be torsion-free.
In $T_n$ we test only the marks of the specified letter. In the
alternating step we must keep the vertex groups embedded while
attaching a family of equations with shared coefficients.

There are two independent inductions in the proof. The outer induction
is on the number $n$ of traversals. To establish $T_n$ we may use
$S_m$ for $2m\leq n$. We first derive each such $S_m$ using only
$T_s$ with $s<2m$. Within this argument, and again for $T_n$ with
nonzero exponent sum, we use Lemma~\ref{lem:descent}. A lift can
preserve the number of traversals, but the coefficients which we
follow then lie in the kernel allowed by that lemma.

A distinction between the two conclusions will be useful. In $S_m$
the map from $A*B$ usually has a kernel. When the relation is
written instead as $\prod_\nu a_\nu x b_\nu x^{-1}=1$, the two
\emph{original} factors can remain freely independent. The
conjugated factor $xBx^{-1}$ is the one constrained by the equation.
This observation is used for a whole family of letters in
Section~\ref{sec:grid}.
\section{Embeddings and abelian covers}\label{sec:covers}

\subsection{Keeping an earlier presentation faithful}

We first give an elementary way to extend a faithful permutation
representation across one equation. It will allow us to take increasing
unions of presentations even when the coefficient groups have torsion.

\begin{lemma}[Stability]\label{lem:stability}
Suppose a presentation has fixed vertex groups and one independent
letter per equation. Each equation is either a word in its letter and
one vertex group, or has the form
\begin{equation}\label{eq:two-vertices}
                        \prod_\nu a_\nu x b_\nu x^{-1}=1
\end{equation}
with coefficients in two specified vertices. Allow a free product of
the vertex groups before the equations are imposed.
\begin{enumerate}
\item Suppose all vertex maps into every finite subpresentation are
injective. Then each finite subpresentation embeds in every larger one.
If all finite subpresentations belong to $\mathcal H$, the full group
belongs to $\mathcal H$ and every vertex embeds.
\item In a fixed diagram replace each of a family of free vertex
factors by a subgroup containing the coefficients used there. If these
subgroups embed in the resulting group, then this group embeds upon
restoring the original factors, and each restored factor embeds.
\end{enumerate}
Here restricting the set of equations also removes their corresponding
letters. In the second assertion each occurrence of a factor is restored
with the same embedding of its subgroup.
\end{lemma}

\begin{proof}
Let $H$ and $P$ be two groups and let $C$ embed in both. Act on
$H\times P$ by left translation in the first and second coordinates,
writing $\rho$ and $\sigma$ for these actions. There is a permutation
$s$ with
\begin{equation}\label{eq:align}
                    s\sigma(c)s^{-1}=\rho(c)\qquad(c\in C),
\end{equation}
where the two occurrences of $c$ stand for its prescribed images.
Choose representatives for the right cosets of $C$ in each group.
Write the coordinates uniquely as $(c_1 h_0,c_2 p_0)$. Interchanging
$c_1$ and $c_2$ and keeping $h_0,p_0$ fixed gives $s$.

Let $H$ be an earlier group and $P$ the result of adding one equation
and its letter. We use the given embeddings of the incident vertex
groups into both. In the one-vertex case represent $H$ by $\rho$ and the
new letter by $s\sigma(x)s^{-1}$. This satisfies the equation by
\eqref{eq:align}. In the two-vertex case choose $s$ for the first
vertex and $t$ for the second. Represent the new letter by
$z=s\sigma(x)t^{-1}$. For every $b$ in the second vertex,
\[
                  z\rho(b)z^{-1}=s\sigma(x b x^{-1})s^{-1}.
\]
The entire equation becomes $s\sigma(\prod_\nu a_\nu x b_\nu
x^{-1})s^{-1}=1$. Hence in either case we have a representation of $P$
restricting to the faithful action $\rho$ of $H$. This proves that
$H\to P$ is injective without assuming it in the construction.

Iterate for finite inclusions. A word trivial in the full presentation
admits an expression as a finite product of conjugates of relators
and their inverses. All letters in this expression, including letters
of the conjugating words, occur in a finite subpresentation. Thus the
full group is the increasing union of the embedded finite stages.
Lemma~\ref{lem:class-closure} applies.

For the second assertion take $H$ to be the restricted diagram and
take $P$ to be the free product of the factors to be restored. For
each such factor align the two actions of its specified subgroup by
\eqref{eq:align}. Use that conjugate of the second-coordinate action
on the entire factor, keeping the same first-coordinate action on
$H$. These choices agree on every required subgroup, so all the
old equations hold. This proves both injections. In particular it
proves the corresponding assertion for an amalgam of two groups over
any common subgroup.
\end{proof}

\subsection{Reading a word from a sheet}

We use a form of Reidemeister--Schreier rewriting
\cite[\S2.3]{MKS}. The next construction records the kernel of an abelian quotient inside
a larger presentation. The extra free generators keep the contributions
of different vertex groups separate. We use a lattice $Q$, by which
we mean a free abelian group of finite rank, written additively.

Start with the free product of groups $H_v$ and the free group on
letters $x_e$. Give each $e$ endpoints $v,w$, possibly equal.
A word follows a path if it uses coefficients in the group at the
current vertex and traverses each edge in its specified direction or
backwards. We impose closed path words as relators, obtaining $G$.
The letters remain independent generators before imposing the words,
including letters that would be set to one in a maximal tree convention.

Let $\chi\colon G\to Q$ restrict to $q_v$ on $H_v$ and write
$\delta_e=\chi(x_e)$. Put $K_v=\ker q_v$. For every coset
$C\in Q/q_v(H_v)$ choose $r_C\in C$, with $r_{[0]}=0$.
For $u\in C$ choose $s_v(u)\in H_v$ such that
\[
             q_v(s_v(u))=u-r_C,\qquad s_v(0)=1.
\]
Use one free copy $K_{v,C}$ for each pair $(v,C)$ and a letter $y_{e,u}$
for each pair $(e,u)$. In a reading starting at sheet $u$, use
the following rules, updating the sheet after each step.
\begin{equation}\label{eq:reading}
\begin{array}{ccl}
\toprule
\text{step}&\text{new sheet}&\text{letter or coefficient recorded}\\
\midrule
 h\in H_v &u'=u+q_v(h)&
       [s_v(u)h s_v(u')^{-1}]_{v,[u]}\\
 x_e &u+\delta_e &y_{e,u}\\
 x_e^{-1}&u-\delta_e &y_{e,u-\delta_e}^{-1}\\
\bottomrule
\end{array}
\end{equation}
The first label belongs to the indicated kernel since $u,u'$ lie in
the same coset. Write $\widetilde G$ for the presentation on these
copies and letters with the reading of every relator at every starting
sheet imposed. No additional relations are imposed between the copies.

\begin{lemma}[Cover]\label{lem:cover}
With the preceding choices, $\ker\chi$ embeds in a free product of
$\widetilde G$ with a free group. Hence $\widetilde G\in\mathcal H$
implies $G\in\mathcal H$. If $K_{v,[0]}$ embeds in $\widetilde G$,
then $H_v$ embeds in $G$.

Moreover, an original certificate on a letter gives a simultaneous
certificate on the lifts, testing separately the occurrences of each
fixed $y_{e,u}$ in each lifted word.
\end{lemma}

\begin{proof}
Introduce a free letter $l_{v,u}$ for every vertex and sheet. In
$\widetilde G*F(\{l_{v,u}\})$ modify each entry of the last column of
\eqref{eq:reading} by multiplying on the left by $l_{v,u}$ at its
initial vertex and sheet, and on the right by $l_{w,u'}^{-1}$ at its
final vertex and sheet. Call these free letters spokes. For instance,
the new reading of $x_e$ at $u$ is
\[
                         l_{v,u} y_{e,u} l_{w,u+\delta_e}^{-1}.
\]
Consecutive spokes cancel along a path, leaving conjugate relators
for closed paths of displacement zero.

Denote the modified reading of a word $a$ by $D_u(a)$. This reading
is defined on all words in the free product, even those which are
not paths. It satisfies
\begin{equation}\label{eq:crossed}
                    D_u(ab)=D_u(a)D_{u+\chi(a)}(b).
\end{equation}
In each factor $H_v$, adjacent spokes and intermediate section
values cancel, so multiplication is respected. An inverse traversal
undoes a traversal. Since each defining relator has zero displacement
and reads as the identity at every sheet, \eqref{eq:crossed} respects
the normal closure of the relators. Thus $D_0$ is a homomorphism on
$\ker\chi$.

There is a homomorphism back to $G$. Send a kernel copy by its natural
map into $G$ and, for $e$ from $v$ to $w$, set
\begin{equation}\label{eq:readback}
 l_{v,u}\longmapsto s_v(u)^{-1},\qquad
 y_{e,u}\longmapsto s_v(u)x_e s_w(u+\delta_e)^{-1}.
\end{equation}
Indeed, the unmodified reading of a closed relator maps to a conjugate
of that relator. Each modified step maps to the original step.
The composite on $\ker\chi$ is its inclusion in $G$, proving the first
embedding. The closure properties in Section~\ref{sec:hierarchy}
give the assertion on $\mathcal H$.

If $h\in H_v$ dies in $G$, it lies in $K_v$ and $D_0(h)$ is the
conjugate by $l_{v,0}$ of its image in $K_{v,[0]}$. This proves the
vertex assertion. Finally, restrict \eqref{eq:readback} to
$\widetilde G$ and compose with the original certificate. Before
composition, a marked prefix starting at $(v_0,h)$ and ending at the
positive start $(v,u)$ of the lifted edge has image
\[
                        s_{v_0}(h)\,P\,s_v(u)^{-1},
\]
where $P$ is the original marked prefix. This also holds just after
a negative traversal. For the same geometric letter the two outside
factors are fixed, so the required marks remain distinct.
\end{proof}

\subsection{Attaching the lifts which split}

Suppose there are finitely many edge types $e$, each occurring only in
its own equation. Let $N_e$ be the number of its traversals in that
equation. In the lift starting at $0$ let $E_e\subseteq Q$ be the set
of marked sheets, ignoring repetitions. In the lift starting at $u$
the labels of the traversals are indexed by $u+E_e$. Call the type
\emph{split} if $|E_e|\geq2$. For a type that does not split,
the letter in its equation can still occur $N_e$ times.

\begin{lemma}[Split lifts]\label{lem:split}
Suppose the lifted presentation retaining all the coefficient groups
and only the letters and equations of the unsplit types belongs to
$\mathcal H$. Assume a simultaneous certificate as in
Lemma~\ref{lem:cover}. If $T_s$ is available for $1\leq s<N_e$ for
each split type $e$, the full lifted group belongs to $\mathcal H$
and the retained group embeds in it.
\end{lemma}

\begin{proof}
Choose an integral linear functional $p$ on $Q$ separating the distinct
elements of each $E_e$. In coordinates one can take
$(1,t,\ldots,t^{d-1})$ since each nonzero difference excludes only
finitely many integers $t$. If no type splits there is nothing to do.
For every split type let $a_e^+$ and $a_e^-$ be the unique maximizing
and minimizing offsets for $p$.

Add the lifted equations in levels $p(u)$ in the order
\[
                         0,\ 1,\ -1,\ 2,\ -2,\ \ldots .
\]
At zero and at each new upper level reserve, for the equation $(e,u)$,
the letter $y_{e,u+a_e^+}$. At each new lower level reserve
$y_{e,u+a_e^-}$. At an upper level the index of the reserved letter
has $p$-value strictly larger than any index used earlier for that
type. At the same level another equation of the same type can use
that letter only at its own maximum. Equality of the indices would
then imply equality of the starting sheets. Other types use different
letters. The argument at a lower level uses the minimum and reversed
inequalities.

At each level first adjoin freely the new letters used there which
have not been reserved. Adjoin the reserved letters one by one with
their own equations. Their multiplicities are positive and less than
$N_e$ since another offset occurs. All other terms of each equation
are now in the preceding group. Composing its natural map to the full
lifted presentation with the certificate tests just the occurrences
of the reserved letter. Thus $T_s$ gives membership and embeds the
whole preceding group.

A level can contain infinitely many sheets. Enumerate them and take
the increasing union, then take the increasing union over levels.
Every equality from the defining relations has a finite derivation
and thus holds at some stage containing its letters. Any unused
letters may finally be adjoined freely. This proves both conclusions.
\end{proof}
\section{Partial rectangles and alternating relations}\label{sec:grid}

Fix either hierarchy $\mathcal H$ and an integer $n\geq 2$. Throughout
this section assume $T_s$ for $1\leq s<n$. We prove $S_m$ whenever
$2m\leq n$. The case of equality is essential.

The obstruction to applying $T_s$ directly is easy to see. Inserting a
letter $x$ to conjugate the second factor of an alternating relation
produces $2m$ occurrences of $x^{\pm1}$. A cover may separate some of
these occurrences. When all of them stay together, each sheet carries
an equation of the original length. We organize these equations by
rows and columns. Shared tuples of coefficients then supply characters
for a second cover.

\subsection{Two kinds of rectangle}

Let $I,J$ be countable sets of rows and columns. A countable set $E$ of cells
comes with maps $r\colon E\to I$ and $\ell\colon E\to J$. We allow missing
cells, repeated cells and unused vertices. For the moment $E$ is finite.
Take $D,B\in\mathcal H$. Write $B_j$ for the $j$th factor of
$B^{*J}$ and $b^{(j)}$ for the image of $b\in B$ in that factor.
The group $P$ of the diagram is obtained from
\[
  D * B^{*J} * F(x_e\mid e\in E)
\]
by imposing the equations
\begin{equation}\label{eq:grid-cell}
  R_e=\prod_{\nu=1}^{m_e}
       c_{e,\nu}\,x_e\, b_{i,\nu}^{(j)}\,x_e^{-1}=1,
  \qquad i=r(e),\quad j=\ell(e),\quad 2m_e\leq n .
\end{equation}
Here $c_{e,\nu}\in D$, and the entire ordered tuple of elements
$b_{i,\nu}\in B$, including its length, is the same along a row.
We take $m_e\geq 1$. An empty equation just contributes a free letter.

Require a simultaneous certificate $\phi\colon P\to L$, with $L$
torsion-free. To specify the marks, fix a cell, suppress $e$, and put
\[
  U_1=1,\qquad V_\nu=U_\nu c_\nu,\qquad
  U_{\nu+1}=V_\nu x b_{i,\nu}^{(j)}x^{-1}.
\]
In $P$ we have $U_{m_e+1}=U_1$. The list whose images must be
distinct for this cell is
\begin{equation}\label{eq:grid-marks}
  (V_\nu,U_{\nu+1})_{\nu=1}^{m_e}
  \quad\text{read as a list of }2m_e\text{ elements}.
\end{equation}
In particular $\phi(b_{i,\nu}^{(j)})\ne 1$, by comparison of $V_\nu$
with $U_{\nu+1}$. Thus every right coefficient is detected in $B$,
by composing the map from $B$ to the corresponding column with $\phi$.
Likewise $\phi(c_\nu)\ne 1$, by comparison of $U_\nu$ with $V_\nu$,
using the last mark for $U_1$.

We consider the following two sets of additional hypotheses.

\begin{description}
\item[Visible rows.]
There are characters $f_i\colon D\to\mathbb Z$ and integers
$d_j\ne 0$ such that for each cell
\begin{equation}\label{eq:grid-visible}
 f_k\Bigl(\prod_{\nu=1}^{m_e} c_{e,\nu}\Bigr)
   =\begin{cases}
      d_{\ell(e)} & k=r(e),\\
      0 & k\ne r(e).
    \end{cases}
\end{equation}
Only the product of the left coefficients is tested. The characters
may take nonzero values on its individual factors even off the specified
row.

\item[Rows as free factors.]
There is a group $A\in\mathcal H$ with
$D=A^{*I}$, a free product of copies $A_i$ of $A$, and
\begin{equation}\label{eq:grid-free}
  c_{e,\nu}=a_{\ell(e),\nu}^{(r(e))}.
\end{equation}
Thus the tuple in $A$ is constant down each column, just as the tuple
in $B$ is constant along each row. No characters on $A$ are prescribed.
\end{description}

In both cases we shall prove
\begin{equation}\label{eq:grid-conclusion}
  P\in\mathcal H
  \qquad\text{and}\qquad
  D * B^{*J}\longrightarrow P
  \quad\text{is injective}.
\end{equation}
The free product in this conclusion uses the original copies of the
vertex groups. The conjugated copies $x_e B_{\ell(e)} x_e^{-1}$ satisfy
the displayed cell equations.

\subsection{Embeddings and the induction hypothesis}

We first explain why individual vertex embeddings suffice for
\eqref{eq:grid-conclusion}. Regard the left side as a family of groups
$C_i$, taking the single group $D$ in the visible case and the groups
$A_i$ in the free-factor case. Each cell meets just one left vertex and one
right vertex. Write $H$ for the free product of all these vertices.
Suppose they embed individually in $P$. Represent $H$ and $P$ by left
translations on the first and second coordinates of $H\times P$,
respectively, writing the representations as $\rho$ and $\sigma$.
For each vertex choose a permutation $s_i$ or $t_j$ conjugating its
$\sigma$-action to its $\rho$-action. These are the alignments of
Lemma~\ref{lem:stability}. Indeed, the two actions are free, and
writing both coordinates in right cosets of the vertex subgroup lets
one interchange the two vertex coordinates.

Represent $H$ by $\rho$ and send the letter of a cell with endpoints
$C_i,B_j$ to
\[
                         s_i\,\sigma(x_e)\,t_j^{-1}.
\]
Each left coefficient then acts by $s_i\sigma(c_{e,\nu})s_i^{-1}$,
and the image of each conjugated right coefficient is
$s_i\sigma(x_e b_{i,\nu}^{(j)}x_e^{-1})s_i^{-1}$. The equation holds
because its image is $s_i\sigma(R_e)s_i^{-1}$. The letters are
independent, so these choices give a single representation of $P$
restricting to the faithful representation $\rho$ of $H$.
This proves the required injection. The image of the representation
is countable.

We prove the assertion with visible rows first, and then the assertion
with rows as free factors. In each proof apply Lemma~\ref{lem:descent}
to $B$ with a finite list $M$ of detected elements of $B$. The assertion for
$(B,M)$ quantifies over all finite diagrams of the specified kind
whose right coefficients belong to $M$. All other data, including the
left group, are allowed to vary. We can take the list of all the right
coefficients of any given finite diagram by \eqref{eq:grid-marks}.
For $M$ empty there are no cells and the conclusion follows from
closure under free products (Lemma~\ref{lem:class-products}).

We explain the two passages needed in both inductions.
\begin{enumerate}
\item
For localization, take a finitely generated subgroup $B'\leq B$
containing $M$, and replace \emph{every} column by its copy of $B'$.
The map of the resulting presentation to $P$ gives the certificate by
composition. The tuples and all left data are unchanged. Once the
localized assertions hold, Lemma~\ref{lem:stability} embeds the
localized diagrams on enlarging $B'$ in all columns. In detail, each
copy of $B'$ acts faithfully in the localized diagram. Its action can be
aligned separately with the restriction of the regular action of $B$,
keeping a single faithful action of the localized diagram. All
relations use only elements of $B'$ on the right. This gives the
embedding and preserves each column. Exhausting $B$ by such subgroups
gives $P$ as an increasing union. Every word in the coefficient free
product already occurs in one of the localized products.
\item
For passage in the set of cells, keep all vertices fixed and take the
letters and equations of a finite subset of cells. Restriction of the
certificate means composition with the natural map to the full diagram,
whose injectivity is yet to be proved. If the assertion holds for every
finite subset, Lemma~\ref{lem:stability} gives the conclusion for the
countable family. In fact, upon adjoining one cell the two incident
vertices embed both before and after the adjunction. Aligning their two
actions as above realizes the new letter while keeping the old diagram
faithful. Thus the finite diagrams embed along an exhaustion. This
argument only uses the embeddings for finite subsets.
\end{enumerate}

\subsection{The rows of total displacement zero}

The first part of the descent step is common to both proofs. Let
$q\colon B\twoheadrightarrow Q$ and $K=\ker q$ be as in
Lemma~\ref{lem:descent}, with $Q$ free abelian of finite rank, written
additively. Here $B$ is finitely generated, $M$ is nonempty, and $q$
is arbitrary of positive finite rank. Assume the assertion of the
current kind over $K$ for every finite list of elements
$sbs^{-1}\in K$ with $s\in B$ and $b\in M$. Such elements are detected
in $K$ by restriction of the detecting maps on $B$.
For each used row put
\[
     w_i=\sum_\nu q(b_{i,\nu}),\qquad
     E_0=\{e\in E\mid w_{r(e)}=0\},\qquad E_1=E\setminus E_0 .
\]
All cells in a given row belong to the same part. Let $P_0$ retain all
the original vertex groups and just the letters and equations of $E_0$.

\begin{lemma}\label{lem:grid-zero}
Under the preceding descent hypothesis, $P_0$ satisfies
\eqref{eq:grid-conclusion} in either case.
\end{lemma}

\begin{proof}
If $E_0$ is empty this is free product closure. Otherwise use $q$ on
every $B_j$ and zero on $D$ and all the letters. This defines a map
$P_0\to Q$ since $w_{r(e)}=0$ for $e\in E_0$. Use one section
$s\colon Q\to B$ with $s(0)=1$ in all the columns. After absorbing the spokes of
Lemma~\ref{lem:cover}, the left group is
$D^{*Q}$ with factors $D_h$, and there is one copy $K_j$ of $K$
per column. If a block of \eqref{eq:grid-cell} starts at sheet $h$,
its lift is
\begin{equation}\label{eq:grid-lift}
 c_{e,\nu}^{(h)}\, x_{e,h}\, \bigl(s(h)b_{i,\nu}s(h')^{-1}\bigr)^{(j)}\, x_{e,h'}^{-1},
 \qquad h'=h+q(b_{i,\nu}).
\end{equation}
The next block starts at $h'$. The two marked sheets of this block
are $h$ and $h'$. Consequently a cell splits if and only if some
$q(b_{i,\nu})$ is nonzero. This criterion tests individual
displacements even though their sum is zero.

First keep only the unsplit lifts. Each such equation, starting at $h$,
uses just the letter $x_{e,h}$. Its row is $(i,h)$, its column is $j$,
and its right tuple in $K$ is
\[
                      \bigl(s(h)b_{i,\nu}s(h)^{-1}\bigr)_\nu .
\]
The use of the same section in all columns makes this a tuple depending
only on $(i,h)$. In the visible case define $f_{i,h}$ to agree with
$f_i$ on $D_h$ and to vanish on the other factors of $D^{*Q}$. These
characters satisfy \eqref{eq:grid-visible} with the original $d_j$.
In the free-factor case regroup $D^{*Q}$ as the free product of the $A_{i,h}$.
The left tuple in $A$ is still $(a_{j,\nu})_\nu$, independent of
$(i,h)$.

To construct one certificate, map the lifted presentation to $P$.
Send $D_h$ to $D$, $K_j$ to $B_j$ by inclusion, and
$x_{e,h}$ to $x_e(s(h)^{(j)})^{-1}$. Each block in
\eqref{eq:grid-lift} maps to its original block, as is seen by
cancelling the two section values. Following this map by $\phi$ gives
the marks in \eqref{eq:grid-marks}. For a split lift this also proves
distinctness on the sublist belonging to any one geometric letter.

For any finite subset of the unsplit lifts its right coefficients form a
finite list of the allowed conjugates in $K$. Apply the descent
hypothesis to this subset, keeping the full group $D^{*Q}$ and all the
$K_j$. By the finite passage above the entire unsplit diagram belongs
to $\mathcal H$ and contains these vertices. Keep the letters of the split types
in reserve. Now Lemma~\ref{lem:split} adds all the split lifts.
Their original types are finite in number, and the multiplicity at a
chosen extreme sheet is strictly smaller than $2m_e\leq n$. Thus only
the assumed $T_s$ are used. The embeddings of every $D_h$ and $K_j$
are preserved.

By Lemma~\ref{lem:cover} the kernel of $P_0\to Q$ embeds in the lifted
group with the free spokes restored. Lemmas~\ref{lem:class-closure}
and~\ref{lem:class-products} therefore give $P_0\in\mathcal H$.
The left group embeds by the injection of $D_0$ at sheet zero.
An element of $B_j$ killed in $P_0$ has zero displacement and lies
in $K_j$. Its lifted label at zero is the element itself, since
$s(0)=1$, so injectivity of the lifted vertex map forces it to be
trivial.
This gives all individual injections and hence
\eqref{eq:grid-conclusion}.
\end{proof}

\subsection{Independent characters on the left}

\begin{lemma}\label{lem:grid-visible}
Every finite diagram with visible rows satisfies
\eqref{eq:grid-conclusion}.
\end{lemma}

\begin{proof}
Use the first induction described above. After localization and the
empty-list case, take $q$ as in the descent step.
Lemma~\ref{lem:grid-zero} gives the conclusion for $P_0$. We can
suppose $E_1$ nonempty.

Choose $\lambda\colon Q\to\mathbb Z$ nonzero on every nonzero $w_i$.
Indeed, in a basis for $Q$ the functionals with coordinate vectors
$(1,t,\ldots,t^{d-1})$, $d=\operatorname{rank}Q$, fail any one of the
finitely many tests at only finitely many integer values of $t$.
Put $\beta=\lambda q$ and $u_i=\lambda(w_i)$ on the used rows. Define
a character $\chi$ on $P_0$ by
\begin{equation}\label{eq:grid-weights}
  \chi|_D=-\sum_{i\in r(E_1)} u_i f_i,\qquad
  \chi|_{B_j}=d_j\beta,\qquad
  \chi(x_e)=0\quad(e\in E_0).
\end{equation}
The sum runs over distinct rows, once each. For a cell in $E_0$ its
left product has value zero by \eqref{eq:grid-visible}, and its right
product has value $d_j u_i=0$. Thus $\chi$ is well defined.

Now adjoin to $P_0$ the independent letters for $E_1$ and their
equations. This presents $P$, since all relations already imposed in
$P_0$ involve only the earlier letters and the original vertices.
Giving the new letters value zero extends $\chi$ to $P$. In fact the
two contributions of a cell in $E_1$ are
\[
  \chi\Bigl(\prod_\nu c_{e,\nu}\Bigr)=-u_i d_j,
  \qquad
  \chi\Bigl(\prod_\nu b_{i,\nu}^{(j)}\Bigr)=d_j u_i .
\]
They cancel, and the right contribution is nonzero. For at least one
$\nu$ we therefore have
$\chi(U_{\nu+1})-\chi(V_\nu)=\chi(b_{i,\nu}^{(j)})\ne 0$.
Every new equation splits.

Apply Lemmas~\ref{lem:cover} and~\ref{lem:split} to this last
presentation with $P_0$ as a single coefficient group, using the image
of $\chi$ as the lattice if necessary. The certificate is the original
map $\phi$ on $P$. Before the split attachments the lifted coefficient
groups are copies of $\ker(\chi|_{P_0})$ and hence belong to
$\mathcal H$. They embed in their free product with the unused letters.
The split attachments preserve them and use only $T_s$ for
$s<2m_e\leq n$ in cell $e$. It follows that $P\in\mathcal H$ and
$P_0\to P$ is injective. The coefficient embedding for $P_0$ now gives
the one for $P$. This closes the descent step.
\end{proof}

The timing of \eqref{eq:grid-weights} is important. The first cover
uses the same $q$ in every column to keep the conjugated tuple constant
along each lifted row. Only after those rows have been assembled do we
scale the columns by $d_j$. These factors allow one character to cancel
the two contributions in every remaining equation simultaneously.

\begin{example}[Two rows and two scales]\label{ex:grid}
Let $D$ be free on $a_0,a_1,z$ and $B=\langle b\rangle$ infinite cyclic.
Take rows $0,1$, columns $1,2$, and $d_1=1,d_2=2$. In the cell $(i,j)$
take the left tuple $(z,z^{-1}a_i^{d_j})$. On the right take $(b,b^{-1})$
in row $0$ and $(b,b)$ in row $1$. The exponent sums in $a_0$ and $a_1$
give $f_0$ and $f_1$.

There is a simultaneous certificate in $\ZZ$. Send $a_0,a_1,z$ to
$0,-2,5$ respectively, send $b^{(j)}$ to $d_j$ and all edge letters
to zero. The two contributions to each relator sum to zero and
the four marks are
\[
                        5,\quad 5+d_j,\quad (1-2i)d_j,\quad 0 .
\]
They are distinct in each cell.

Use $q(b)=1$. The first cover is taken only on row $0$, with
displacement $1$ in both columns. In either column the lift starting
at $h$ uses the four marked sheets $h,h+1,h+1,h$. A highest or lowest
letter therefore occurs twice. After this row has been imposed,
\eqref{eq:grid-weights} gives $-2f_1$ on $D$ and $d_j q$ on column $j$.
It still kills row $0$. Reading row $1$ from zero now gives
\[
\begin{array}{c@{\qquad}rrrr@{\qquad}rr}
\toprule
 &\multicolumn{4}{c}{\text{marked sheets}}&
 \multicolumn{2}{c}{\text{total contributions}}\\
 \text{column}&V_1&U_2&V_2&U_3&\text{left}&\text{right}\\
\midrule
 1&0&1&-1&0&-2&2\\
 2&0&2&-2&0&-4&4\\
\bottomrule
\end{array}
\]
The two middle marks in each cell give the two extremes, each used
once. The common displacement $1$ used earlier would fail to kill the
last equation with the prescribed left character.
\end{example}

\subsection{Reversing the remaining cells}

\begin{proposition}\label{prop:grid-free}
Every finite diagram with rows as free factors satisfies
\eqref{eq:grid-conclusion}.
\end{proposition}

\begin{proof}
Start the second induction on $B$ with the same choice of monitored
elements. The assertion for visible rows is now available for any
right group in $\mathcal H$. Use Lemma~\ref{lem:grid-zero} with the
current induction hypothesis to obtain $P_0$. Assume $E_1$ nonempty.
Choose $\lambda$ and $\beta=\lambda q$ as above. In $P_0$ each column
$j$ has its own character
\[
  g_j|_{B_j}=\beta,\qquad g_j|_{B_k}=0\ (k\ne j),\qquad
  g_j|_D=0,\qquad g_j(x_e)=0\ (e\in E_0).
\]
This prescription respects all the equations of $P_0$ since
$\lambda(w_i)=0$ on their rows.

Take $P_0$ as a single left group, and introduce fresh right groups
$A'_i$, one copy of $A$ for every original row. Denote the copy of
$a\in A$ in $A'_i$ by $\widetilde a^{(i)}$. For $e\in E_1$ introduce a letter
$y_e$ and the equation
\begin{equation}\label{eq:grid-reverse}
 \prod_{\nu=m_e,\ldots,1}
   \bigl(b_{i,\nu}^{(j)}\bigr)^{-1}
   y_e \bigl(\widetilde a^{(i)}_{j,\nu}\bigr)^{-1} y_e^{-1}=1 ,
 \qquad i=r(e),\quad j=\ell(e),
\end{equation}
where the product is taken in decreasing order and the first
coefficient of each block is read in $P_0$. Call the resulting group
$P_1$.

The new row is $j$ and the new column is $i$. The new right tuple
depends only on $j$, by the original common left tuple condition.
For the left product of \eqref{eq:grid-reverse} the character $g_k$
gives zero for $k\ne j$ and gives
\[
                             d'_i=-\lambda(w_i)\ne 0
\]
for $k=j$. This value depends only on the new column $i$, by the
original common right tuple condition. Set $d'_i=1$ on any new column
with no cell. We have exactly \eqref{eq:grid-visible}.

To check the certificate, map $P_0$ naturally to $P$, send $A'_i$ to
the original $A_i$ in $P$, and send $y_e$ to $x_e^{-1}$. Each new
relator maps to $x_e^{-1}R_e^{-1}x_e$, so this defines a homomorphism
$\pi\colon P_1\to P$. For a fixed cell write $x=x_e$. Just before
block $\nu$ of the reversed word the prefix maps to
$x^{-1}U_{\nu+1}x$. This starts at $1$ since $U_{m_e+1}=1$.
Multiplication by the inverse right coefficient of the original word,
then by the rest of the reversed block, gives the two marks
\[
                         x^{-1}V_\nu x,\qquad x^{-1}U_\nu x .
\]
The second is also the prefix for the next block, proving the formula
by induction. Thus the list, up to a fixed conjugation, uses each
entry of \eqref{eq:grid-marks} once, with $U_1=U_{m_e+1}$. It follows
that $\phi\pi$ is a simultaneous certificate.

Lemma~\ref{lem:grid-visible} now gives $P_1\in\mathcal H$ and embeddings
of $P_0$ and all the $A'_i$ in $P_1$. We still have to compare $P$ with
$P_1$, since the latter contains two copies of each original row.
Define $\iota\colon P\to P_1$ by the following choices.
\begin{itemize}
\item Use the copies in $P_0$ for every $B_j$ and for every $A_i$
incident to an $E_0$ cell. Use $A'_i$ for all other rows.
\item Keep $x_e$ in $P_0$ for $e\in E_0$, and send $x_e$ to $y_e^{-1}$
for $e\in E_1$.
\end{itemize}
The free product description of $D$ makes the choices on the row
groups compatible. Every $E_0$ equation holds in $P_0$. A row meeting
$E_1$ cannot meet $E_0$, so each remaining relation uses the fresh
copy of its row. Its conjugated inverse is precisely
\eqref{eq:grid-reverse}. This proves that $\iota$ is well defined.
The composite $\pi\iota$ fixes every vertex and every original letter.
Hence $P$ embeds in $P_1$ and belongs to $\mathcal H$ by heredity.

Each original vertex maps under $\iota$ either through its embedding
in $P_0$ or to a fresh copy $A'_i$. Its map to $P$ must therefore be
injective. The permutation argument above gives injectivity of the
full coefficient free product. This closes the second induction.
\end{proof}

In particular the same results hold for countably many cells with a
common bound $n$, by Lemma~\ref{lem:stability}. Once $T_s$ is known
for every $s$, the bound may be dropped by choosing it separately on
each finite subset.

\subsection{The one-cell case}

\begin{proposition}\label{prop:alternating}
For $m\geq 1$, the statements $T_s$ with $1\leq s<2m$ imply $S_m$
in either hierarchy.
\end{proposition}

\begin{proof}
Take $n=2m$. Let $G$ be the quotient of $A*B$ by the alternating
relation $\prod_{\nu=1}^m a_\nu b_\nu=1$, with the prescribed
certificate on its $2m$ syllable prefixes. Use one row, one column,
and the single equation
\[
                   \prod_{\nu=1}^m a_\nu x b_\nu x^{-1}=1 .
\]
Its group $P$ maps to $G$ by setting $x=1$. Under this map the marks
\eqref{eq:grid-marks} are the alternating syllable prefixes in cyclic
order, starting just before $b_1$ and ending just before $a_1$.
Composing with the certificate of $G$ verifies the hypothesis of
Proposition~\ref{prop:grid-free}. Hence $P\in\mathcal H$ and both
vertex groups embed.

The map $G\to P$ given by $a\mapsto a$ on $A$ and
$b\mapsto xbx^{-1}$ on $B$ respects the alternating relation.
It is a section of $P\to G$, so $G\in\mathcal H$. The composites
$A\to G\to P$ and $B\to G\to P$ are a vertex embedding and a conjugate
of a vertex embedding, respectively. This gives both injections into
$G$ and proves $S_m$.
\end{proof}
\section{One variable over a coefficient group}\label{sec:variable}

Fix either hierarchy $\mathcal H$. Let $A\in\mathcal H$, and write the
relative presentation in $T_n$ as
\[
 G=\langle A,x\mid R=1\rangle,\qquad
 R=x^{\epsilon_1}U_1\cdots x^{\epsilon_n}U_n,
 \qquad U_i\in A .
\]
Each $\epsilon_i$ is $1$ or $-1$. We read the indices cyclically. To obtain this form,
move the initial coefficient to the end and multiply consecutive
coefficients in $A$. This conjugates the relator and translates all marks
on the left by the same element in the certificate. Keep an identity
coefficient whenever two traversals are consecutive.

Write $f\colon A\to L$ and $g\in L$ for the images of $A$ and $x$ in
the torsion-free certificate group. Put
\[
 b_i=\frac{1-\epsilon_i}{2},\qquad c_i=\frac{1+\epsilon_i}{2}.
\]
If $p_i$ is the $i$th mark, the values immediately before and after the
traversal are $p_i g^{b_i}$ and $p_i g^{c_i}$. Thus
\begin{equation}\label{eq:variable-transition}
 p_i g^{c_i} f(U_i)=p_{i+1}g^{b_{i+1}} .
\end{equation}
Conversely, distinct $p_i$ satisfying these equations give a certificate.
Indeed, start reading at $p_1 g^{b_1}$. The last equation returns the
reading to its start, and translating the whole reading on the left
normalizes the initial value to $1$.

\subsection{Nonzero exponent sum}

The cover can produce many equations of the original length. We keep
their common coefficient group and allow a separate letter for each
equation. The exponent-sum matrix below is diagonal with nonzero
diagonal entries. Thus the injectivity assertion alone would also
follow from the theorem on nonsingular systems announced in
\cite[Theorem~1]{OAE}. We prove injectivity together with membership
in $\mathcal H$ without invoking that result.

\begin{proposition}\label{prop:variable-nonzero}
Assume $n\ge 2$ and $T_s$ for $1\le s<n$. Let $J$ be finite and put
\[
 G_J=\left\langle A,(x_j)_{j\in J}\ \middle|\
  R_j=\prod_{i=1}^{l_j} x_j^{\epsilon_{ji}}U_{ji}=1
  \quad(j\in J)\right\rangle .
\]
Suppose $1\le l_j\le n$, each $e_j=\sum_i\epsilon_{ji}$ is nonzero,
and there is a simultaneous certificate, testing the marks separately
in each $R_j$. Then $G_J\in\mathcal H$ and $A\to G_J$ is injective.
\end{proposition}

\begin{proof}
A letter occurring once can be eliminated by its equation, fixing all
other generators. Discard these equations and assume $l_j\ge 2$. Write
$g_j$ for the image of $x_j$, and use $b_{ji},c_{ji},p_{ji}$ as in
\eqref{eq:variable-transition}.

\paragraph{Choosing the elements for descent.}
For each remaining equation choose an element $m_j\in A$ whose image
under $f$ is nonidentity. We specify its position in the spelling as
well as its value.

If both signs occur, choose a cyclic transition
$(\epsilon_{ji},\epsilon_{j,i+1})=(-1,1)$ and take $m_j=U_{ji}$.
The marks obey $p_{ji}f(U_{ji})=p_{j,i+1}$, so $f(m_j)\ne1$.
If the signs are constant, there are indices $i,k$ with
$f(U_{ji})\ne f(U_{jk})$. Otherwise, writing $u$ for the common
image, the marks advance by right multiplication by $g_j u$ in the
positive case and by $u g_j^{-1}$ in the negative case. After $l_j$
advances the reading returns to the first mark. Torsion-freeness of $L$
forces the multiplier to equal $1$, contrary to distinctness of the
first two marks. In this case take
\[
 m_j=U_{ji}U_{jk}^{-1}.
\]
In particular these elements are detected in the sense of
Lemma~\ref{lem:descent}, even when $A$ has torsion.

For a finite list $M$ of detected elements of $A$, let
$\mathcal P(A,M)$ assert the conclusion for every finite certified
system of the stated kind with $l_j\ge2$ and with a choice of the
indicated form in $M$ for each equation, satisfying $f(m_j)\ne1$.
The coefficients, signs and number of equations can vary. The preceding
argument gives such a list for the given system. For the empty list
there can be no equations, so the assertion holds.

The assertion localizes. Given a finite set of words to be tested,
choose a finitely generated subgroup $A_0\le A$ containing their
coefficients, all $U_{ji}$ and the list $M$. The certificate restricts.
Assuming $\mathcal P(A_0,M)$, the localized group $D_0$ belongs to
$\mathcal H$ and contains $A_0$ faithfully. The presentation over $A$ is
the pushout of $D_0$ and $A$ over $A_0$. Both groups embed by
Lemma~\ref{lem:stability}. Hence the words lie in an embedded copy of
$D_0$. This proves the localization implication by heredity and closure
under increasing unions. The pushout is used only for injectivity.

For the descent step of Lemma~\ref{lem:descent} assume $A$ is
finitely generated and $M$ is nonempty. Fix any surjection
$q\colon A\twoheadrightarrow Q$ onto a free abelian group of positive
finite rank, written additively. Put $K=\ker q$. Assume
$\mathcal P(K,M')$ for every finite list $M'$ in $K$ consisting of
$A$-conjugates of members of $M$.

\paragraph{Which equations stay on a single marked sheet?}
The unique displacement of $x_j$ compatible with $R_j$ over the
rational vector space $Q\otimes_{\mathbb Z}\mathbb Q$ is
\[
 d_j=-\frac{1}{e_j}\sum_i q(U_{ji}).
\]
Compare successive marks starting at a sheet $h$. The traversal at $i$
ends at $h+c_{ji}d_j$, and the next traversal must begin at
$h+b_{j,i+1}d_j$ if its mark is also $h$. Thus all marks of $R_j$
lie on one sheet if and only if
\begin{equation}\label{eq:variable-aligned}
 c_{ji}d_j+q(U_{ji})=b_{j,i+1}d_j
 \qquad\text{for every } i .
\end{equation}
Let $J_0$ be the set of indices satisfying
\eqref{eq:variable-aligned}, and put $J_1=J\setminus J_0$.

For $j\in J_0$ one has $d_j\in Q$. Indeed, some cyclically adjacent
signs agree, since strict alternation would give $e_j=0$. For such a
pair, \eqref{eq:variable-aligned} gives $d_j=-q(U_{ji})$ for two
positive signs and $d_j=q(U_{ji})$ for two negative signs. This
integrality allows us to use $Q$ itself for the whole first subsystem,
regardless of the displacements in $J_1$.

\paragraph{The first subsystem.}
Set $D=G_{J_0}$, omitting the letters of $J_1$. The map $q$ extends
to $\chi_0\colon D\to Q$ by $x_j\mapsto d_j$. Choose a section
$s\colon Q\to A$ of $q$ with $s(0)=1$. There is a single coefficient
component since $q$ is onto. Index the lifts of $R_j$ by the common
marked sheet $h\in Q$. The initial sheet is $h+b_{j1}d_j$, which
runs through $Q$ exactly once as $h$ varies. After absorbing the spokes
as in Lemma~\ref{lem:cover}, the lifted group $\widetilde D$ is
obtained from $K$ by adjoining one letter $y_{j,h}$ for each
$(j,h)\in J_0\times Q$ and imposing the corresponding equation
\begin{equation}\label{eq:variable-lift}
 \prod_{i=1}^{l_j} y_{j,h}^{\epsilon_{ji}}V_{ji,h}=1,\qquad
 V_{ji,h}=s(h+c_{ji}d_j)\,U_{ji}\,s(h+b_{j,i+1}d_j)^{-1}.
\end{equation}
Equation~\eqref{eq:variable-aligned} puts every $V_{ji,h}$ in $K$.
Every new letter belongs to just one equation, with the original
sequence of signs. In particular the exponent sum is unchanged.

Use $f|_K$ on $K$ and assign to $y_{j,h}$ the value
\[
 f(s(h))\,g_j\,f(s(h+d_j))^{-1}.
\]
The new marks can be taken to be $p_{ji} f(s(h))^{-1}$. Substitution
in \eqref{eq:variable-transition} cancels the section factors at the
end of each traversal and at the beginning of the next one. This gives
one certificate for the entire lifted system.

The selected positions still give the required elements for descent.
At a negative-to-positive transition the new coefficient is
$s(h)m_js(h)^{-1}$. For uniform signs, $c_{ji}$ and $b_{j,i+1}$
are independent of $i$. Consequently
\[
 V_{ji,h}V_{jk,h}^{-1}
   =s(h+c_{ji}d_j)\,m_j\,s(h+c_{ji}d_j)^{-1}.
\]
These elements lie in $K$ and remain detected by $f|_K$. Thus every
finite subsystem of \eqref{eq:variable-lift} satisfies the induction
hypothesis over $K$. It lies in $\mathcal H$ and contains $K$
faithfully. To enlarge a finite subsystem, the added equations have
their own letters and meet the old presentation only in $K$. By
Lemma~\ref{lem:stability} the old subsystem embeds in the enlarged
one. The union has presentation \eqref{eq:variable-lift}, so
$\widetilde D\in\mathcal H$ and $K\to\widetilde D$ is injective.

For clarity, the comparison with $D$ can be made directly on words.
Reading from $u\in Q$, record $a\in A$ by
$s(u)a s(u+q(a))^{-1}$ and $x_j$ by $y_{j,u}$, advancing the sheet
by $q(a)$ and $d_j$ respectively. The inverse traversal at $u$ records
$y_{j,u-d_j}^{-1}$. If $F_u(w)$ denotes this reading in $\widetilde D$,
then
\[
 F_u(vw)=F_u(v)F_{u+\chi_0(v)}(w).
\]
The coefficient rule respects multiplication by cancellation of the
middle section factors, and every $R_j$ reads as a defining relation
at every $u$. The rule therefore descends to $D$ and gives a
homomorphism $F_0\colon\ker\chi_0\to\widetilde D$. The reverse
assignment on $K$ is induced by $A\to D$, and on the new letters is
\[
 y_{j,h}\longmapsto s(h)x_js(h+d_j)^{-1}\quad\text{in }D .
\]
It takes each lifted relator to a conjugate of $R_j$, and sends
$F_u(w)$ to $s(u)w s(u+\chi_0(w))^{-1}$. Hence $F_0$ is injective.
We obtain $D\in\mathcal H$ by heredity and extension by $Q$. An element
of $A$ killed in $D$ must lie in $K$, and its reading at $0$ is its
image under $K\hookrightarrow\widetilde D$. Thus $A\hookrightarrow D$.

\paragraph{Attaching the other equations.}
Regard the equations of $J_1$ as equations over $D$. The original
certificate induces a homomorphism $D\to L$ and still gives the
prescribed distinct marks. If $J_1$ is empty the proof is complete.
Otherwise choose a positive integer $N$ divisible by
all $|e_j|$ for $j\in J_1$. Use the character
\[
 \chi|_D=N\chi_0,\qquad \chi(x_j)=Nd_j\in Q\quad(j\in J_1).
\]
It kills each remaining relator since
$e_jNd_j+N\sum_i q(U_{ji})=0$. We take its image as the covering
lattice. Multiplication by $N$ is injective on the rational vector
space, so failure of \eqref{eq:variable-aligned} still gives at least
two marked sheets for every $j\in J_1$.

In this cover the old coefficient groups are copies of
$\ker\chi_0$ indexed by cosets of $NQ$ in the image of $\chi$.
A fractional $d_j$ may give an edge between different components.
All existing relations have already been imposed in $D$. Hence the
initial lifted group is a free product of the kernel copies, with
any retained free letters, and belongs to $\mathcal H$. By
Lemma~\ref{lem:split} we may attach the split lifts. Each reserved
extreme letter occurs at least once and fewer than $l_j$ times in its
equation. Its marks are the marks from the corresponding occurrences
of $x_j$, with common endpoint factors as in Lemma~\ref{lem:cover}.
Thus the attachment uses $T_s$ with $1\le s<l_j\le n$ and preserves
the earlier group. The exhaustion in Lemma~\ref{lem:split} preserves
the kernel copies as well. Lemma~\ref{lem:cover} now gives
$G_J\in\mathcal H$ and $D\hookrightarrow G_J$. Composing with the
inclusion of $A$ finishes the proof.
\end{proof}

\subsection{Zero exponent sum}

\begin{proposition}\label{prop:variable-balanced}
Assume $S_m$ for every $m\ge1$ with $2m\le n$. Then $T_n$ holds
for any certified spelling with $\sum_i\epsilon_i=0$.
\end{proposition}

\begin{proof}
Normalize the marks by $p_1 g^{b_1}=1$. Put $z_1=0$ and
$z_{i+1}=z_i+\epsilon_i$, so $z_{n+1}=z_1$. The coefficient $U_i$
is read at height $w_i=z_{i+1}$. Write
\[
 \ell=\min_i w_i,\qquad H=\max_i w_i .
\]
The walk has steps of size one, so $\ell<H$. For each $r\in\mathbb Z$
let $A_r$ be a copy of $A$, with $a^{(r)}$ denoting the copy of $a$.
Define
\[
 P_t=\prod_{i=1}^n U_i^{(t+w_i)},\qquad
 B=\left(\mathop{\ast}_{r\in\mathbb Z}A_r\right)
       \big/\langle\!\langle P_t\ (t\in\mathbb Z)\rangle\!\rangle .
\]
These are the relations in the integer cover for $x\mapsto 1$ and
$A\mapsto 0$, after collapsing the line of $x$-edges. To check the
identification, the shift $a^{(r)}\mapsto a^{(r+1)}$ induces an
automorphism of $B$ since it takes $P_t$ to $P_{t+1}$. In the
semidirect product by this shift, let $X$ be the positive generator
of the cyclic factor. Sending $x$ to $X$ and $a$ to $a^{(0)}$
takes $R$ to $P_0$, by moving all powers of $X$ to the right.
Conversely $a^{(r)}\mapsto x^r a x^{-r}$ takes $P_t$ to
$x^t R x^{-t}$ and intertwines the shift with conjugation by $x$.
The resulting maps are inverse on generators. It suffices to prove
$B\in\mathcal H$ and injectivity of the copies $A_r\to B$.

\paragraph{Cuts at a highest or lowest level.}
The assignments
\[
 \psi(a^{(r)})=g^r f(a)g^{-r}
\]
kill all $P_t$, by the same conjugation formula. Fix $t$ and one
extreme $E\in\{\ell,H\}$. A visit is an index $i$ with $w_i=E$.
If $E=H$ the incident signs are $(\epsilon_i,\epsilon_{i+1})=(1,-1)$.
If $E=\ell$ they are $(-1,1)$. For a fixed extreme the pairs of
incident traversals for different visits are disjoint. An arrival
at that extreme cannot also be a departure from it. Thus the number
$m$ of visits satisfies $1\le m$ and $2m\le n$.

The cuts just before and just after $U_i^{(t+w_i)}$ in $P_t$ have
respective prefix values under $\psi$
\begin{equation}\label{eq:variable-cuts}
 g^t p_i g^{c_i}g^{-(t+w_i)}
 \qquad\text{and}\qquad
 g^t p_{i+1}g^{b_{i+1}}g^{-(t+w_i)} .
\end{equation}
Indeed, the first is the product of the preceding conjugated
coefficients, as follows by moving the accumulated power of $g$ in
the original prefix to the right. Multiplying by the conjugated
coefficient and applying \eqref{eq:variable-transition} gives the
second. The formula also covers the final cut since the relator closes.

At the top, $c_i=b_{i+1}=1$ for every visit. At the bottom both
exponents vanish. In either case the $2m$ values in
\eqref{eq:variable-cuts} are distinct because they are the $2m$
different incident marks multiplied by common factors on the left and
right. Rotate $P_t$ to start at the first chosen visit and group the
coefficients between visits into blocks. The resulting spelling is
\[
 C_1D_1\cdots C_mD_m,
\]
where each $C_k$ is a single coefficient in $A_{t+E}$ and every
$D_k$ uses only other levels. Its cuts before the $2m$ syllables are
precisely the preceding cuts after one common left translation.
In particular the certificate tests the intervening blocks even when
they are evaluated in a group where earlier shifted relations hold.

\paragraph{Adjoining the shifts.}
Begin with the free product of $A_r$ for $\ell\le r<H$.
Adjoin $A_H$ and impose $P_0$ using the top visits. The two factors
are the fresh copy and the whole preceding group. The homomorphism
$\psi$ on these factors gives the certificate just checked. Hence
$S_m$ gives membership in $\mathcal H$ and injectivity of both factors.

Suppose the shifts already imposed form the interval $[a,b]$ of
integers. The current group has the presentation on copies from
$a+\ell$ through $b+H$, with precisely $P_a,\ldots,P_b$ imposed.
For $t=b+1$ the copy $A_{t+H}$ is fresh and every other level of
$P_t$ lies in the current interval of copies. Use the top cuts.
For $t=a-1$ the fresh copy is $A_{t+\ell}$ and we use the bottom
cuts. In each case $\psi$ descends through every relation already
imposed. Applying $S_m$ for the number of visits at the chosen end
embeds both the entire previous group and the new copy. The universal
property of adjoining a free factor and imposing the one relation
gives precisely the asserted presentation for the enlarged interval.

Extend alternately at the two ends. Every copy and every shifted
relation eventually occurs. If a word from an earlier stage dies in
$B$, its expression as a product of conjugates of the $P_t^{\pm1}$
uses finitely many shifts and finitely many levels in the conjugating
words. It therefore dies at a finite later stage, and injectivity of
the intervening maps makes it trivial at the original stage. Thus $B$
is an increasing union of the stage groups and all $A_r$ embed.
Closure under such unions and extension by $\mathbb Z$ gives
$G\in\mathcal H$, with $A$ embedded through $A_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sim}]
In $T_1$ the equation determines $x$ uniquely as an element of $A$,
and elimination leaves $A$ unchanged. Suppose now that $n\ge2$ and
$T_s$ holds for every $1\le s<n$. For each $2m\le n$,
Proposition~\ref{prop:alternating} gives $S_m$ using only $T_s$ with
$s<2m$. Proposition~\ref{prop:variable-nonzero} for a single letter
and Proposition~\ref{prop:variable-balanced} now give $T_n$. In
particular, when $n=2m$ the use of $S_m$ precedes the proof of $T_n$.
Induction gives every $T_n$ and every $S_m$ in either hierarchy.
\end{proof}
\section{From a word to a one-relator group}\label{sec:roots}

We now supply the certificates required by Theorem~\ref{thm:sim}.
Weinbaum's theorem says that no nonempty proper subword of a
cyclically reduced relator vanishes in its group \cite{Weinbaum}.
See also \cite[Theorem~3.1]{Linton} for this formulation.
The torsion theorem \cite[Theorem~1]{KMS} gives torsion-freeness for
a nonempty cyclically reduced nonpower relator. Together they allow us
to take the group itself as the certificate group in the nonpower case.
Brodski\u{\i} and Howie proved the stronger conclusion of local
indicability for torsion-free one-relator groups \cite{Brodskii,Howie82}.
We only need torsion-freeness as a property of the target.

We give the argument used in the formal proof. It explains how
to use a torsion-free target before torsion-freeness of the presented
group is known. A word here is a finite string of letters with signs.
We distinguish the string from its free group value when discussing
its positions.

\subsection{Rewriting with an integral weight}

Let $W$ be nonempty and cyclically reduced on $X$, with at least two
distinct generators occurring. For a function $p\colon X\to\ZZ$
let $h(U)$ be the sum of the signed weights of the letters in $U$.
Choose an occurring generator $t$ with $p(t)\ne 0$ and $h(W)=0$.

Here is a choice adapted to an occurring generator $x$ which we want
to omit. Let $e_z$ be the exponent sum of $z$ in $W$. If $e_x=0$ take
$t=x$ and put weight $1$ on $x$ and zero elsewhere. Otherwise choose
another occurring generator $t$, set
\[
                         p(t)=e_x,\qquad p(x)=-e_t,
\]
and set all other weights to zero.

Beginning at height $u$, erase the occurrences of $t^{\pm1}$,
but count their weights. At height $k$ record a positive occurrence of
$z\ne t$ as $z_k$ and a negative occurrence as $z_{k-p(z)}^{-1}$.
After each step update the height by its signed weight. Denote the
resulting word by $D_u(U)$ and put $V=D_0(W)$. In particular
\begin{equation}\label{eq:rewrite-join}
                  D_u(UU')=D_u(U)D_{u+h(U)}(U').
\end{equation}

\begin{lemma}\label{lem:rewrite}
The word $V$ is nonempty, cyclically reduced and strictly shorter
than $W$. If $W$ is not a repetition of a shorter word, neither is
$V$. If $W=ABC$ with $B$ nonempty and proper and $h(B)=0$, then
$D_{h(A)}(B)$ is a nonempty proper subword of $V$.
\end{lemma}

\begin{proof}
Each retained letter, with its index and sign, determines the heights
immediately before and after it. Between consecutive retained letters
in the circular word there is a reduced string of $t$'s of signed
length $k$, possibly zero. The change of height there is $kp(t)$.
This statement also holds across the initial cut since $h(W)=0$.
Thus the indexed letters determine the missing string uniquely.
Consecutive inverse indexed letters would have no missing string
between them and would cancel already in $W$. The same argument for
an ordinary segment shows that rewriting preserves free reduction.
Both erased and retained letters occur, giving the length bounds.

If the indexed sequence repeats, the intervening strings repeat with
exactly the same period, including the string across the cut. Starting
at a retained letter therefore makes $W$ a repetition. A cyclic
rotation of a repeated word is a repetition of a cyclically rotated
block, proving the second assertion.

Finally, neither $B$ nor its circular complement $CA$ can consist
only of erased letters. Each is a nonempty reduced word of weight
zero, whereas a nonempty reduced string of $t$'s has nonzero weight.
Apply \eqref{eq:rewrite-join} to obtain the last assertion.
\end{proof}

\subsection{An HNN extension for the indexed letters}

Use as base group
\[
                      J=G(X\times\ZZ,V).
\]
Suppose the Freiheitssatz holds for $V$, in the form that deleting
any occurring generator leaves the remaining generators freely
generating a subgroup. Fix a set $Y$ of rows meeting the support of
$V$. Let $l$ and $b$ be the least and greatest indices occurring in
these rows, taken together. Keep all indices on the other rows.
Impose the shift by one on the pairs
\begin{equation}\label{eq:strip-shift}
 z_k\longmapsto z_{k+1}
 \quad\text{for }z\notin Y,\ k\in\ZZ,\quad
 \text{or for }z\in Y,\ l\leq k<b .
\end{equation}
The source of the shift omits an occurring generator at the top,
and the target omits one at the bottom. They freely generate
isomorphic subgroups of $J$. The HNN extension $M$ with stable letter
$s$ satisfying $s z_k s^{-1}=z_{k+1}$ on \eqref{eq:strip-shift}
therefore contains $J$ by the normal form theorem \cite[I, \S5]{Serre}.
If $J$ is torsion-free then $M$ is torsion-free. Indeed, cyclically
reduce a representative up to conjugacy. If there is a stable letter,
every positive power of the cyclically reduced form is reduced with
a stable letter, hence nontrivial by Britton's lemma~\cite{Britton}. Otherwise the
element is conjugate into $J$.

Put $u_z=s^{-l} z_l s^l$ for $z\ne t$. Then $s^k u_z s^{-k}=z_k$
at all allowed indices, namely all indices outside the selected rows
and $l\leq k\leq b$ in them. Define
\[
              \theta(t)=s^{p(t)},\qquad
              \theta(z)=u_zs^{p(z)}\quad(z\ne t).
\]
Moving powers of $s$ to the right, for any word whose recorded
letters are allowed we obtain
\begin{equation}\label{eq:strip-read}
               s^k\theta(U)=D_k(U)\,s^{k+h(U)}\quad\text{in } M.
\end{equation}
For $z^{-1}$ this uses $s^{k-p(z)}u_z^{-1}$, which explains the
index on a negative letter. All of $V$ is allowed, so
$\theta(W)=1$. Both $\theta$ and $h$ descend to $G(X,W)$.

\begin{proposition}[Magnus and Weinbaum]\label{prop:subword}
If $W$ is nonempty and cyclically reduced, the Freiheitssatz holds
for $W$, and every nonempty proper subword of $W$ represents a
nonidentity element of $G(X,W)$.
\end{proposition}

\begin{proof}
We prove both statements by induction on length, allowing all
countable alphabets. If only one generator occurs, $W$ is a power
with all signs equal. The group is the free product of the free
group on the unused generators and a cyclic group of order $|W|$.
Both assertions follow.

Otherwise, fix an occurring $x$ and choose $p,t$ as above. The shorter
word $V$ satisfies the two assertions by induction. Suppose a nonempty
reduced word $U$ avoiding $x$ dies in $G(X,W)$. Then $h(U)=0$.
Its rewriting at any height is nonempty and reduced, by the argument
of Lemma~\ref{lem:rewrite}.

If $x\ne t$, use $Y=\{x\}$ in the construction. Every recorded letter
of $U$ is allowed, and $D_0(U)$ misses every generator in the $x$ row.
It is nontrivial in $J$ by the Freiheitssatz for $V$, contradicting
\eqref{eq:strip-read} and the embedding of $J$ in $M$.

If $x=t$, all other weights vanish. Use $Y=X$. Now $l<b$ since
some nonempty circular string of $t$'s occurs between retained letters,
changing the height. Starting $U$ at $l$ keeps the entire rewriting
at $l$. It omits an occurring generator at $b$, giving the same
contradiction by \eqref{eq:strip-read} with $k=l$.

For the subword assertion use $Y=X$. Let $W=ABC$ and suppose a
nonempty proper $B$ dies. Then $h(B)=0$. All letters of
$D_{h(A)}(B)$ are allowed. By Lemma~\ref{lem:rewrite} it is a
nonempty proper subword of $V$, nontrivial in $J$ by induction.
But \eqref{eq:strip-read} with $k=h(A)$ would make it trivial in $M$.
\end{proof}

\subsection{A torsion-free target for a root}

\begin{lemma}\label{lem:from-separation}
Suppose $R$ is nonempty and cyclically reduced and there is a
homomorphism $G(X,R)\to L$ to a torsion-free group in which every
nonempty proper subword of $R$ has nonidentity image.
Then $G(X,R)\in\mathcal C$.
\end{lemma}

\begin{proof}
Choose a generator $x$ occurring in $R$ and distinguish it as the
variable over $A=F(X\setminus\{x\})$. The marked cuts for the
occurrences of $x^{\pm1}$ are different circular positions. A collision
of positions for two occurrences could only come from $x^{-1}x$,
including across the cut. Between two distinct marked positions, taken
in linear order after identifying the final cut with the first, lies
a nonempty proper subword. Equal images of the marked prefixes would
kill this subword. Thus the given map is a certificate. Apply $T_n$
in $\mathcal C$ with $n$ the number of occurrences of $x^{\pm1}$.
\end{proof}

\begin{proposition}\label{prop:root}
If $R$ is a nonempty cyclically reduced word which is not a
repetition of a shorter word, then $G(X,R)\in\mathcal C$ and
$G(X,R)$ is torsion-free.
\end{proposition}

\begin{proof}
Induct on the length of $R$. In the one-generator case the hypothesis
forces length one, so elimination gives a free group. Otherwise use
$W=R$ in Lemma~\ref{lem:rewrite}. The shorter $V$ has the same
nonrepetition property, so $J$ is torsion-free by induction.
Proposition~\ref{prop:subword} supplies the embeddings required in
\eqref{eq:strip-shift}. With $Y=X$ the group $M$ is torsion-free.
Use the homomorphism
\[
                  (\theta,h)\colon G(X,R)\longrightarrow M\times\ZZ.
\]
A proper nonempty subword of nonzero weight survives in the second
coordinate. A subword of weight zero survives in the first, by
\eqref{eq:strip-read} at its actual starting height and the subword
assertion for $V$. Lemma~\ref{lem:from-separation} proves membership
in $\mathcal C$. Torsion-freeness now follows from
Lemma~\ref{lem:class-closure}.
\end{proof}

Thus the induction needs the injection of the shorter group $J$ into
the HNN extension. For the original group, separation of the indicated
finite set suffices.

\subsection{Powers and a cyclic factor}

\begin{proof}[Proof of Theorem~\ref{thm:structure}]
Cyclically reduce a representative of $r$ by conjugation, which
preserves the normal closure. If the result is empty, the group is
free. Otherwise choose a shortest nonempty block $R$ for which the
cyclically reduced word is a concatenation of $m$ copies of $R$.
Then $R$ is cyclically reduced and has no shorter period dividing its
length. For a cyclically reduced word this is equivalent to being a
nonpower in the free group. Indeed, cyclically reducing a proposed
root expresses it as $uVu^{-1}$ with the concatenation reduced and
$V$ cyclically reduced. Its positive powers reduce to $uV^k u^{-1}$,
and cyclic reduction of the result forces $u$ empty.

Proposition~\ref{prop:root} deals with $G(X,R)$. To handle all $m$,
write $C_m=\langle c\mid c^m=1\rangle$ and take the presentation
\begin{equation}\label{eq:power}
                 D=\langle F(X)*C_m\mid R c^{-1}=1\rangle .
\end{equation}
Sending $c$ to $R$ and fixing $X$ gives a map to $G(X,R^m)$.
In the opposite direction the elements of $X$ in $D$ satisfy
$R^m=1$. The two maps are inverse since $R=c$ in $D$.

Fix an occurring generator $x$ in $R$. Regard \eqref{eq:power} as
a one-variable presentation over $F(X\setminus\{x\})*C_m$, a
group in $\mathcal W$. The map $D\to G(X,R)$ fixing $X$ and
killing $c$ is a certificate. Its target is torsion-free and the
marks are exactly those of $R$, distinct by
Proposition~\ref{prop:subword} and the cut argument in
Lemma~\ref{lem:from-separation}. Apply $T_n$ in $\mathcal W$.
This proves $D\in\mathcal W$ and embeds the entire coefficient group.
In particular $c$ retains order $m$. One can also see the order
directly from Proposition~\ref{prop:subword} applied to $R^m$,
since $R^k$ is a nonempty proper prefix for $0<k<m$.
If $m>1$, the group cannot belong to $\mathcal C$ by
Lemma~\ref{lem:class-closure}. If $m=1$ it belongs to $\mathcal C$
by Proposition~\ref{prop:root}.
\end{proof}
\section{Proper Hilbert space actions}\label{sec:action}

We now pass from the closure rules of Section~\ref{sec:hierarchy} to
isometric actions. For permanence under increasing unions, passage
from a finite-index subgroup to its ambient group, and extensions
with amenable quotient, see \cite[Propositions~6.1.1 and~6.1.5,
Example~6.1.6]{CCJJV} and \cite[Lemma~4.1]{Cornulier}.
We give the details using a finite-set criterion that
requires control of only one displacement threshold at a time.

All groups in this section are countable and discrete, and all Hilbert
spaces are real.  For an isometric action \(\alpha\) of \(G\) on \(E\),
metric properness means that
\[
           \{g\in G\mid \|\alpha(g)0\|\le R\}
           \quad\text{is finite for every }R\ge 0 .
\]
The choice of basepoint is immaterial, since
\[
  \bigl|\,\|\alpha(g)0\|-\|\alpha(g)x-x\|\,\bigr|\le 2\|x\|.
\]
We write \emph{proper} for metrically proper throughout this section.

\subsection{The free group action}

Haagerup established the free-group case using positive definite
functions of word length \cite{Haagerup}. We use the tree action
with weights to handle a countably infinite basis directly.
Let \(F=F(X)\) be a free group.  Give the basis elements distinct
positive integer weights \(w(x)\), and give \(x^{-1}\) the weight of
\(x\).  Let \(\lambda\) act on \(E=\ell^2(F\times F)\) by simultaneous
left translation of the two indices.  A step from \(u\) to \(v=ux^{\pm1}\)
in the Cayley tree contributes the vector
\[
                 w(x)(\delta_{(u,v)}-\delta_{(v,u)}).
\]
Let \(b(g)\) be the sum of these vectors along a path from \(1\) to
\(g\).  A backtrack contributes zero, so the sum depends only on the
endpoint.  Concatenating a path to \(g\) with the translate by \(g\) of
a path to \(h\) gives
\[
                     b(gh)=b(g)+\lambda(g)b(h).
\]
Hence \(\alpha(g)\xi=b(g)+\lambda(g)\xi\) defines an affine isometric
action.  A reduced path traverses each unoriented edge at most once.
Its successive contributions are orthogonal, whence for a reduced word
\(g=x_1^{\epsilon_1}\cdots x_k^{\epsilon_k}\) we have
\[
                      \|b(g)\|^2=2\sum_{i=1}^k w(x_i)^2 .
\]
A bound on this expression bounds both \(k\) and the weights of the
letters that occur.  Only finitely many words satisfy these two bounds.
This proves properness, including for a basis of countably infinite rank.

\subsection{A finite-set criterion}

Call a map \(v\colon G\to E\) \emph{invariant in distance} if
\[
               \|v(gx)-v(gy)\|=\|v(x)-v(y)\|
                    \qquad(g,x,y\in G).
\]
The following observation lets us work with such maps before constructing
an action.  Suppose \(b\colon G\to E\) is invariant in distance and
\(b(1)=0\).  For each \(g\in G\) the assignment
\[
                 b(x)\longmapsto b(gx)-b(g)
\]
preserves norms and pairwise distances, hence inner products by real
polarization.  The squared norm of a finite linear combination is
determined by these inner products.  It follows that the assignment
respects all linear relations and extends to a linear isometry \(U_g\)
of the closed linear span of \(b(G)\) into itself.  On the spanning
vectors we have
\[
 U_gU_h b(x)=U_g\bigl(b(hx)-b(h)\bigr)=b(ghx)-b(gh)=U_{gh}b(x).
\]
Thus \(U_1=1\), \(U_{g^{-1}}=U_g^{-1}\), and the affine isometries
\(\xi\mapsto U_g\xi+b(g)\) form an action with orbit map \(b\).
The closed span is separable because \(G\) is countable.

\begin{lemma}\label{lem:action-criterion}
A group \(G\) admits a proper affine isometric action on a Hilbert space
if and only if for each finite \(A\subseteq G\) and \(\varepsilon>0\)
there is a map \(v\) from \(G\) to the unit sphere of a Hilbert space,
invariant in distance, such that
\begin{align}
   \|v(g)-v(1)\|^2 &\le \varepsilon \qquad (g\in A),
                       \label{eq:small-action}\\
   \{g\in G\mid \|v(g)-v(1)\|^2<1\}
                   &\text{ is finite}. \label{eq:escape-action}
\end{align}
\end{lemma}

\begin{proof}
Let \(b(g)=\alpha(g)0\) be the orbit map of a proper action on \(E\).
We use the Gaussian kernel of Schoenberg \cite[p.~525]{Schoenberg}.  For
\(t>0\), a concrete realization on the Hilbert direct sum of the tensor
powers of \(E\) is
\[
  \Phi_t(x)=e^{-t\|x\|^2/2}
     \bigoplus_{k=0}^{\infty}\frac{t^{k/2}}{\sqrt{k!}}x^{\otimes k},
       \qquad E^{\otimes 0}=\mathbb R,\quad x^{\otimes 0}=1.
\]
The exponential series gives convergence and the identity
\[
 \langle\Phi_t(x),\Phi_t(y)\rangle
    = e^{-t(\|x\|^2+\|y\|^2)/2} e^{t\langle x,y\rangle}
    = e^{-t\|x-y\|^2/2}.
\]
In particular \(v(g)=\Phi_t(b(g))\) has norm one and is invariant in
distance.  Since
\[
        \|v(g)-v(1)\|^2=2\bigl(1-e^{-t\|b(g)\|^2/2}\bigr),
\]
taking \(t\) sufficiently small gives \eqref{eq:small-action} on \(A\).
For every fixed \(t>0\), displacement squared less than one implies
\(\|b(g)\|^2<2\log(2)/t\).  Properness gives \eqref{eq:escape-action}.

Conversely, exhaust \(G\) by increasing finite sets \(A_n\), \(n\ge 1\).
Choose \(v_n\colon G\to E_n\) as in the criterion with
\(\varepsilon=2^{-n}\) on \(A_n\).  Set
\[
             b(g)=\bigoplus_{n\ge 1}\bigl(v_n(g)-v_n(1)\bigr).
\]
For each \(g\) the squared norms of the summands are bounded by
\(2^{-n}\) for all sufficiently large \(n\).  Thus \(b(g)\) is defined
in the Hilbert direct sum.  It is invariant in distance, and \(b(1)=0\).
For \(N>R^2\), the ball \(\{g\mid\|b(g)\|\le R\}\) is contained in
\[
           \bigcup_{n=1}^N
           \{g\mid \|v_n(g)-v_n(1)\|^2<1\}.
\]
Indeed, outside the union the first \(N\) summands contribute at least
\(N\) to \(\|b(g)\|^2\).  The union is finite by
\eqref{eq:escape-action}.  The preceding construction on the closed
span of \(b(G)\) gives the required proper action.
\end{proof}

\subsection{Induction on cosets}

The next lemma treats the two closure rules together.  The subgroup
may vary with the finite set and the requested accuracy. For the
related transfer of approximation properties by proper cocycles,
see Jolissaint~\cite{Jolissaint}.

\begin{lemma}\label{lem:coset-transfer}
Suppose that for every finite \(A\subseteq G\) and \(\varepsilon>0\)
there is a subgroup \(K\le G\) admitting a proper affine isometric
Hilbert space action, and finite sets \(T\subseteq S\subseteq G/K\)
with \(S\ne\varnothing\) such that
\begin{equation}\label{eq:transfer-core}
       g^{-1}T\subseteq S\quad(g\in A),
       \qquad 2(|S|-|T|)\le \tfrac{\varepsilon}{2}|S|.
\end{equation}
Then \(G\) admits a proper affine isometric Hilbert space action.
\end{lemma}

\begin{proof}
Choose representatives \(s(i)\in G\) of the left cosets \(i\in G/K\).
Index the transition in \(K\) by the output coset,
\[
                   c(g,i)=s(i)^{-1}g\,s(g^{-1}i).
\]
Multiplication and recovery are expressed by the two identities
\begin{equation}\label{eq:coset-recovery}
 \begin{aligned}
  c(gh,i)&=c(g,i)c(h,g^{-1}i),\\
  g&=s(i)c(g,i)s(g^{-1}i)^{-1}.
 \end{aligned}
\end{equation}
Apply Lemma~\ref{lem:action-criterion} in \(K\) to the finite set
\(\{c(g,i)\mid g\in A,\ i\in S\}\) with error
\(\delta=\min\{1,\varepsilon/2\}\).  Let \(v\colon K\to E\) be the
resulting unit vectors.  Define \(w(g)\in\ell^2(G/K,E)\) by
\[
          w(g)_i=|S|^{-1/2}
             \begin{cases}
               v(c(g,i)) & \text{if }g^{-1}i\in S,\\
               0 & \text{otherwise}.
             \end{cases}
\]
Its support is \(gS\), so it has norm one.  In comparing \(w(gx)\)
and \(w(gy)\), reindex the coordinates by \(i\mapsto g^{-1}i\).
Where both entries are supported, the first identity in
\eqref{eq:coset-recovery} gives a common left multiplier in the two
arguments of \(v\), preserving their distance.  Where only one is
supported, the squared distance is \(1/|S|\).  Thus \(w\) is invariant
in distance.

For \(g\in A\), the intersection \(S\cap gS\) contains \(T\).
Each coordinate in the intersection contributes at most
\(\delta/|S|\) to the squared displacement from \(w(1)\).
The symmetric difference has at most \(2(|S|-|T|)\) elements.
Consequently
\[
        \|w(g)-w(1)\|^2
            \le \delta+\frac{2(|S|-|T|)}{|S|}
            \le \varepsilon .
\]
For the escape estimate, put
\(D=\{k\in K\mid \|v(k)-v(1)\|^2<1\}\), a finite set.
If \(\|w(g)-w(1)\|^2<1\), some \(i\in S\) contributes strictly less
than \(1/|S|\).  Necessarily \(j=g^{-1}i\in S\) and \(c(g,i)\in D\).
The second identity in \eqref{eq:coset-recovery} gives
\[
                   g\in\bigcup_{i,j\in S}s(i)D s(j)^{-1}.
\]
This finite union proves \eqref{eq:escape-action} for \(w\).
Lemma~\ref{lem:action-criterion} completes the proof.
\end{proof}

\begin{proposition}\label{prop:action}
Every group in \(\mathcal W\) admits a metrically proper affine
isometric action on a real Hilbert space.
\end{proposition}

\begin{proof}
We induct on the construction of \(G\) in \(\mathcal W\).  In the
base case, Lemma~\ref{lem:base-projection} gives a free subgroup \(K\)
of finite index.  Use the free group action above and apply
Lemma~\ref{lem:coset-transfer} with \(S=T=G/K\).

For the local rule, given \(A\), take \(K=\langle A\rangle\), which
has a proper action by induction.  Every \(g\in A\) fixes the coset
\(K\), so \(S=T=\{K\}\) satisfies \eqref{eq:transfer-core}.

For the cyclic extension rule let \(p\colon G\twoheadrightarrow\mathbb Z\)
and \(K=\ker p\).  By induction \(K\) has a proper action.
Identify \(G/K\) with \(\mathbb Z\), on which \(g\) acts by translation
by \(p(g)\).  Choose \(m\ge 0\) integral with \(|p(g)|\le m\) for all
\(g\in A\), and \(n\ge 0\) integral with \(n+1\ge 8m/\varepsilon\).
Take the integer intervals
\[
                  T=[0,n]\cap\mathbb Z,\qquad
                  S=[-m,n+m]\cap\mathbb Z .
\]
They satisfy \(g^{-1}T\subseteq S\) on \(A\), and
\(2(|S|-|T|)=4m\le \varepsilon |S|/2\).
Lemma~\ref{lem:coset-transfer} gives the desired action in this last case.
\end{proof}
\section{The scope of the action theorem}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A countable alphabet gives a countable free group and hence a countable
quotient. By Theorem~\ref{thm:structure}, $G(X,r)$ belongs to
$\mathcal W$. Proposition~\ref{prop:action} gives a proper affine
isometric action $\rho$ on $H$. For $v,w\in H$,
\[
       \|\rho(g)0\|
       \leq \|v\|+\|\rho(g)v-w\|+\|w\|.
\]
The ball in the theorem is therefore contained in a displacement ball
of radius $\|v\|+R+\|w\|$. A group isomorphism transports the action
and preserves finiteness of these sets.

For completeness, suppose a countable group is given by a presentation
on an arbitrary set $X$. Write $Y\subseteq X$ for the finite support
of $r$. Killing the letters of $Y$ gives a retraction of $G(X,r)$
onto the free group on $X\setminus Y$. Thus $X\setminus Y$ is
countable as well, and the preceding argument applies.
\end{proof}

\begin{corollary}\label{cor:scope}
For any set $X$ and any $r\in F(X)$, the following are equivalent.
\begin{enumerate}
\item $G(X,r)$ admits a metrically proper isometric action on a
real Hilbert space.
\item $G(X,r)$ is countable.
\item $X$ is countable.
\end{enumerate}
Every countable subgroup of $G(X,r)$ admits such an action, regardless
of the size of $X$.
\end{corollary}

\begin{proof}
For the first implication take the union of the finite sets in
\eqref{eq:proper} for $R=1,2,\ldots$. The other implications were
proved above. Now choose a representative word for each element of a
countable subgroup. The union of their supports and the support of $r$
is a countable set $X_0$. The natural map $G(X_0,r)\to G(X,r)$ is
split injective by killing the extra letters. The subgroup in question
lies in its image. Restrict a proper action of $G(X_0,r)$.
\end{proof}

There are two conventions for groups of arbitrary cardinality.
If a single proper action is required, the group
\[
                   \langle a,x_t\ (t\in\RR)\mid a^2=1\rangle
\]
cannot have one. It surjects onto the free group on the $x_t$.
If the property is defined by requiring it on every $\sigma$-compact
open subgroup, as in \cite[Definition~4.9]{Cornulier}, then for
discrete groups it is precisely the assertion about countable subgroups
in Corollary~\ref{cor:scope}. For countable discrete groups these
conventions coincide.
\section{Formal verification}\label{sec:lean}

The Lean~4 development proves Theorems~\ref{thm:main} and~\ref{thm:structure}. We describe how to read
the final statements separately from the induction.

\subsection{The statements}

The file \code{Problem.lean} imports only Mathlib. It defines
\code{Audit416.ProperHilbert} by quantifying over a type $H$, a normed
additive commutative group structure on $H$, a compatible real inner
product space structure, completeness, and a homomorphism
$G\to\operatorname{Isom}_{\mathrm{aff}}(H)$. For every $v,w\in H$ and
every real $R$ the set in Theorem~\ref{thm:main} is required to be
finite. The domain in \code{PositiveStatement} is the quotient of
\code{FreeGroup X} by \code{Subgroup.normalClosure} of the singleton
$\{r\}$. In \code{ExactScope} an arbitrary group is supplied with a
multiplicative equivalence to that quotient.

The main development uses \code{ProperAction}, whose fields give the
action laws, isometry of each map and \eqref{eq:proper}. In
\code{Independent.lean} the inverse map is obtained from the inverse
group element. Mathlib's Mazur--Ulam theorem converts the resulting
isometric equivalence to an affine isometric equivalence.
The triangle inequality gives the two-point formulation. In particular
the definition in \code{Problem.lean} can be inspected without importing
any of the presentation arguments.

\begin{center}
\small
\begin{tabular}{@{}p{0.42\linewidth}p{0.54\linewidth}@{}}
\toprule
Statement & Declaration in the companion files\\
\midrule
Theorem~\ref{thm:main}, countable alphabet & \code{Audit416.positive}\\
Finite alphabet $X=\{0,\dots,n-1\}$ & \code{Audit416.finite_alphabet}\\
Theorem~\ref{thm:structure}, class membership & \code{Haagerup416.presentation_structure}\\
Theorem~\ref{thm:structure}, powers and order & \code{Haagerup416.power_structure}\\
Action criterion for an abstract group & \code{Audit416.classification}\\
Countable subgroups & \code{Audit416.countable_subgroups}\\
Unrestricted counterexample & \code{Audit416.unrestricted_false}\\
\bottomrule
\end{tabular}
\end{center}

The formal statements use groups and Hilbert spaces in Lean's universe
\code{Type}. In \code{StructureCheck.lean} the condition on the root
is expressed as nonrepetition of a cyclically reduced list. The order
calculation uses the proper-prefix argument of
Section~\ref{sec:roots}.

\subsection{The proof in the source files}

In \code{Main.lean} the proof of \code{Haagerup416.proofAtlas416}
applies \code{from_roots} to \code{roots_torsion_free}. The latter
uses \code{Weinbaum.torsionfree} from \code{WeinbaumTorsion.lean}. The earlier reduction in
\code{Finale.lean} that takes a torsion case as an input is unnecessary
for this deduction. The following guide uses paths relative to the
\code{Haagerup416} source directory.

\paragraph{The two classes.}
The predicates \code{Built} and \code{Wide} implement the closure
rules for $\mathcal C$ and $\mathcal W$. For the two uses of
Lemma~\ref{lem:base-projection} see \code{TorsionLayer.lean} and
\code{TorsionShadow.lean}. The latter constructs a free image detecting
the required elements. The general induction principles are
\code{Built.monitored} and \code{Wide.monitored}.

\paragraph{The simultaneous induction.}
The bound on the number of traversals in
\code{Attachment.Smaller} is strict. The declarations
\code{Simultaneous.all_smaller} and \code{WideSimultaneous.all_smaller}
give all bounds. The alternating steps are in \code{GridInduction.lean}
and \code{PowerGridInduction.lean}. For the embeddings see
\code{FinitePass.lean}, \code{Localization.lean}, \code{GridUpgrade.lean}
and the corresponding files prefixed by \code{Power}. In the
nonzero-exponent case the formal induction groups equations with a
fixed sequence of signs. A singleton family suffices for $T_n$.
The presentation in Section~\ref{sec:variable} permits the sequences
to vary in a finite family.

\paragraph{Relators and actions.}
The files \code{Weinbaum.lean} and \code{WeinbaumTorsion.lean} prove
the subword and torsion statements by shortening. The second induction
is applied in \code{PoweredRelator.lean} and \code{RootReduction.lean}.
The file \code{WideProducts.lean} contains
\code{Wide.haagerup}, which gives the proper action. The proof uses the free group action,
finite-index induction and the files beginning with \code{Permanence}.

\subsection{Checking the development}

The full source archive contains the formal proof in \code{anc/lean}.
It uses Lean~4.24.0 \cite{Lean} and the revision of Mathlib
\cite{Mathlib} pinned in the Lake manifest. With the toolchain installed, run \code{lake exe cache get}
and then \code{bash verify.sh} from the Lean project directory.
The script builds the 98 project modules in an empty output directory,
treats warnings as errors and checks the companion statements.
The main theorem and the declarations in the table use only
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.

In a separate environment containing the external dependencies,
\code{Replay.lean} rechecked 3,750 safe nonpartial declarations,
including generated declarations and the companion results.
This check uses Lean's own kernel and the compiled dependencies.
The formal statements specify the scope of the check. The exposition
also uses standard group-theoretic arguments, for example Kurosh's
theorem in Lemma~\ref{lem:base-projection}, where the formal proof
constructs the required maps directly.
\section*{Author contributions and use of AI}
\label{sec:disclosure}\markright{Author contributions and use of AI}
\addcontentsline{toc}{section}{Author contributions and use of AI}

\noindent\textbf{Author contributions.}
George Huo selected the problem and, alongside Yusuf Sheikh, directed
the development and formal verification of the proof, including the
treatment of torsion and the preservation of the vertex embeddings.

\medskip
\noindent\textbf{Use of AI.}
OpenAI's ChatGPT and Codex were used extensively in developing the
mathematical arguments, generating and debugging the Lean formalization,
checking the proof, searching the literature, checking citations and
drafting the manuscript. Separate AI agents
examined the group-theoretic induction, the treatment of torsion and
the construction of the Hilbert space action. The formal checks and
their scope are described in Section~\ref{sec:lean}.

\clearpage
\begingroup
\normalsize
\renewcommand{\refname}{References}
\renewcommand{\markboth}[2]{}

\endgroup
\end{document}